\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,microtype}
\usepackage{amssymb,tikz}
\usepackage[margin=28mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage[hidelinks,bookmarksnumbered,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Oda's conjecture in dimension three]{Oda's conjecture for ample and nef line bundles\\ on smooth toric threefolds}
\author{Mateusz Micha{\l}ek}
\address{Department of Mathematics and Statistics, University of Konstanz,
78457 Konstanz, Germany}
\email{mateusz.michalek@uni-konstanz.de}
\thanks{The author was funded by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation) under project number~580118961.}
\date{27 December 2026}
\hypersetup{pdftitle={Oda's conjecture for ample and nef line bundles on smooth toric threefolds},
pdfkeywords={Toric variety, multiplication of sections, smooth lattice polytope, Minkowski sum, integer decomposition property, lattice width}}
\begin{document}
\begin{abstract}
Let $L$ be an ample line bundle and $A$ a nef line bundle on a smooth
projective toric threefold. We prove that the multiplication map of
their global sections is surjective. A missing monomial would give
two intersecting lattice polytopes without a common lattice point.
We use the degree of a map on the boundary of one of them to show
that, except at small lattice width, exactly eight of their facet
inequalities are needed to witness this obstruction. Five come from
one polytope and three from the other. We exclude this configuration
by interpolating between an ellipsoid and eight lattice points.
The proof is computer-assisted.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Every monomial of degree $a+b$ is a product of monomials of degrees
$a$ and $b$. In geometric terms, on projective space the products of
sections of $\mathcal O(a)$ and $\mathcal O(b)$ span the space of
sections of $\mathcal O(a+b)$, for $a,b\ge0$. To what extent does this
property of projective space persist on other toric varieties?

We work over an algebraically closed field. We answer the following
question of Oda \cite[Problem~3]{Oda} for
smooth toric varieties of dimension three.

\begin{theorem}\label{toric}
Let $X$ be a smooth projective toric threefold, $L$ an ample line
bundle and $A$ a nef line bundle on $X$. Then the map
\[
  H^0(X,L)\otimes H^0(X,A)\longrightarrow H^0(X,L\otimes A)
\]
is surjective.
\end{theorem}

Let $M$ be a lattice, $M^*$ its dual and $M_{\mathbb R}=M\otimes_{\mathbb Z}\mathbb R$.
For a polytope $P\subset M_{\mathbb R}$ denote by $h_P(f)=\max_{x\in P} f(x)$
its support function. We write $P+Q=\{p+q:p\in P,\ q\in Q\}$
for the Minkowski sum. We use outer normal fans. Thus the normal cone
of a face consists of the linear forms attaining their maximum on the
whole face. We say that $Q$ is \emph{compatible} with $P$ if $h_Q$ is
linear on every cone of the normal fan of $P$. Equivalently, the normal
fan of $P$ refines that of $Q$. In particular $Q$ may be a point, a
segment or a polygon in three-space.

Recall that a lattice polytope is the convex hull of finitely many
lattice points. A full-dimensional lattice polytope is \emph{smooth}
if the primitive directions of its edges at any vertex form a basis
of $M$. Here the primitive direction is the step from the vertex
to the next lattice point of the edge. Our main result is the following.

\begin{theorem}\label{main}
Let $P$ be a smooth lattice three-polytope and $Q$ a lattice polytope
compatible with $P$. Then
\[
                (P+Q)\cap M=(P\cap M)+(Q\cap M).
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{toric} assuming Theorem~\ref{main}]
Choose invariant divisors for $L$ and $A$ and let $P,Q$ be their
polytopes in the character lattice. A character is a section if and
only if its orders along the invariant prime divisors, increased by the
respective divisor coefficients, are nonnegative. Hence the monomial
bases are indexed by $P\cap M$ and $Q\cap M$. By the toric dictionary
\cite[Sections 4.3, 6.1 and 6.3]{CLS}, ampleness identifies the fan of
$X$ with the normal fan of $P$ up to sign, and nefness implies global generation.
The Cartier data for $A$ thus give $h_Q$ on each cone, with the sign
change for outer normals. In particular $P$ is smooth, $Q$ is compatible
with $P$ and the polytope of $L\otimes A$ is $P+Q$. Multiplication adds
the exponents. These facts are independent of the characteristic.
Indeed, the affine charts have monomial coordinate rings and the
bends of the support function across walls are the degrees on the
corresponding invariant curves, read from the transition characters
on $\mathbb P^1$.
\end{proof}

Write $w_f(P)=h_P(f)+h_P(-f)$ for the width in direction $f$ and
$n=\min_{0\ne f\in M^*}w_f(P)$ for the lattice width. We write
$\Delta_d$ for the convex hull of the origin and the coordinate
unit vectors in $\mathbb R^d$. The lattice height of $x\in P$
above a facet with primitive outer normal $f$ is $h_P(f)-f(x)$.

Taking $Q=(k-1)P$ for integers $k\ge2$ and using induction gives the
integer decomposition property, also called normality. Every lattice
point of $kP$ is a sum of $k$ lattice points of $P$. For $k=2$
the central symmetry of
\[
                         P\cap(Z-P),\qquad Z\in 2P\cap M,
\]
is very useful. An ellipsoid in this intersection with centre $Z/2$
reduces the problem to estimating the distance of $Z/2$ from the
lattice in the norm of the ellipsoid. Even for two ample line bundles
the intersection $Q\cap(Z-P)$ need have no centre of symmetry.
For example, for $P=2\Delta_3$, $Q=3\Delta_3$ and $Z=(1,1,1)$
it is the unit cube cut by $\sum_i x_i\ge1$ and has seven vertices.

There is a further difficulty with nef bundles. Take the standard simplex
in three-space and truncate its double at the origin. Thus
\[
  Q=\{x_i\ge0,\ \textstyle\sum_i x_i\le1\},\qquad
  P=\{x\in 2Q:\textstyle\sum_i x_i\ge1\}.
\]
In the direction
$(-1,-1,-1)$ a whole triangular facet of $P$ corresponds to a single
point of $Q$. Geometrically, $P$ describes the blow-up of projective
three-space at a point and $Q$ the pullback of a hyperplane.

\subsection{Oda's question}
There are several problems which go under the name of Oda's
conjecture. In his contribution to the Oberwolfach meeting in 1997,
Oda \cite[Problems 3 and 4]{Oda} asked about multiplication by
sections of a nef divisor on a complex projective toric variety
and gave an equivalent vanishing problem
for the ideal of the diagonal. He singled out the case of two ample
divisors on a smooth variety. In the language of polytopes this means
that both normal fans are equal and smooth. Ten years later a whole
Oberwolfach workshop was devoted to projective normality.
Questions 1 and 2 in Maclagan's introduction to the report
\cite[pp.~2287--2288]{HHM} are precisely the integer decomposition problem
and the ample--nef problem. There one also finds the
following observation, attributed to Musta\c{t}\u{a}. If $P,Q$
have the same smooth normal fan, the polytope
\[
             \operatorname{conv}\big((P,0)\cup(Q,1)\big)
\]
is smooth. Indeed at each vertex the extra primitive step joins
corresponding vertices and changes height by one. The section at
height one of its double is $P+Q$. Since a decomposition at height one must use
both levels, normality one dimension higher would settle the ample--ample case. If the fan of $Q$
is strictly coarser, smoothness can fail. In the blow-up example
the vertex $(0,1)$ has three incident edges at height one and
three more joining it to the vertices of the exceptional triangle.

The integer decomposition problem is particularly simple to state
in dimension three. For \emph{any} lattice $d$-polytope $P$,
$d\ge2$, and any integer $k\ge d-1$ one has
\[
 ((k+1)P)\cap M=(kP\cap M)+(P\cap M).
\]
Indeed, triangulate $P$ using all its lattice points. Express a
point on the left as a combination of the vertices of one simplex,
with nonnegative coefficients summing to $k+1$. If they are all
less than one, there must be $d+1$ of them, all positive and
summing to $d$. Subtracting the point from the sum of the vertices
gives an interior lattice point of the simplex, a contradiction.
Thus in dimension three only the sum $P+P$ needs to be considered.
The bound $d-1$ occurs already in the very ampleness theorem of
Ewald and Wessels \cite{EW}, see \cite[Theorem~3.5]{Laterveer}.
For normal generation see Bruns, Gubeladze and Trung \cite{BGT}
and Ogata and Nakagawa \cite{ON}. Ogata \cite[Theorem~2 in the preprint]{OF} attributes
the formula above to Nakagawa's 1994 thesis. See also
\cite[Proposition~1.1]{OS}.

For the integer decomposition property of dilated polytopes see
Cox, Haase, Hibi and Higashitani \cite{CHHH}. Examples showing that
very ampleness does not imply normality are studied in
\cite{HigHoles,BDGM,LMHoles}.

In dimension two even the question about two different polygons
has a positive answer under the fan refinement hypothesis.
Fakhruddin \cite[Theorem~1]{Fakh} proved the result for smooth
projective toric surfaces. Ogata \cite{O06} gave another proof
using the birational geometry of surfaces. Kondo and Ogata
\cite[Theorems 1 and 2]{KO} and, independently, Haase, Nill,
Paffenholz and Santos \cite[Theorem~1.1]{HNPS} removed the
smoothness assumption. A variant of the argument of the latter
authors will play an important role in this paper.

Some results on pairs hold in arbitrary dimension. Ikeda
\cite{Ikeda} showed that the ample--nef property passes from a
smooth projective toric variety to toric projective space bundles
associated to sums of line bundles. In particular one obtains the
result in Picard number two. In this case even two nef line
bundles suffice. The point is that one can first factor a monomial
in the fibre coordinates and then multiply sections on the base.
More generally, let $P$ be smooth and combinatorially equivalent to
a product of simplices. Any two lattice polytopes compatible with $P$
satisfy the addition formula of Theorem~\ref{main}. Curtis, Le and
Lowen \cite[Theorem~1.5 and Section~5]{CLL} give a combinatorial
proof and explain the relation to Ikeda's result.

For normality of Minkowski sums themselves, Higashitani
\cite[Theorem~2.3]{HigSum} proved the integer decomposition property
after dilating each summand by at least its dimension.
Higashitani and Ohsugi \cite[Theorem~1.3 and Corollary~1.4]{HigOhsugi}
obtained this property, a squarefree initial ideal and quadratic
generators for sums of unit simplices, in particular for nestohedra.

Fakhruddin \cite[p.~2303]{HHM} records a suggestion of Payne
to impose a condition on edge lengths.
Gubeladze \cite{Gub} proved the integer decomposition property
when all edges have lattice length at least $4d(d+1)$.
Haase and Hofmann \cite[Corollaries 2.7 and 4.4]{HHof} lowered
this bound to $2d(d+1)$ and obtained a relative version.
For instance, take full-dimensional $P,Q$ as in
Theorem~\ref{main}, now in dimension $d$. It suffices that each
edge of $P$ corresponding to an edge of $Q$ be at least $d$ times
as long, in lattice units. Edges contracted to a point impose no
condition.

Oda's formulation using the diagonal suggests another approach.
Payne \cite[Theorem~1.2]{Payne} characterized diagonal splitting
by the existence of representatives of certain lattice cosets in
an open polytope. For instance, Chou, Hering, Payne, Tramel and
Whitney \cite[Theorem~1.1]{CHPTW} showed that unimodularity of the
whole configuration of primitive ray generators suffices. This
condition is stronger than smoothness, which tests only the bases
occurring in the fan. In the unimodular case the addition problem
for two nef bundles has a particularly simple solution. For any
$Z\in(P+Q)\cap M$ the defining matrix of $Q\cap(Z-P)$ consists of signed rows of this configuration,
so every vertex is integral. One should distinguish normal generation
from questions about generators of the defining ideal and about
Koszulness. For example, Koelman \cite[Theorem~2.7]{Koelman} showed
that the ideal of a toric surface embedded by a complete very ample
system is generated by quadrics and cubics. For the distinction
between splitting the diagonal and simultaneously splitting several
diagonals see Payne's correction \cite{Correction}.

\subsection{Threefolds}
Kondo and Ogata \cite[Theorems 3 and 4]{KO} proved the multiplication
theorem on a Gorenstein toric Fano threefold when the ample bundle
is anticanonical. They also treated an arbitrary ample bundle on
a projective Gorenstein toric threefold when the nef bundle is
anticanonical. On a smooth projective toric threefold Ogata
\cite[Theorems 0.1 and 0.2]{Ogata} proved normal generation for $L$
if $K_X+L$ is not big, using additive notation. In fact, the
existence of \emph{one} such polarization suffices for normal
generation of every ample line bundle on $X$ \cite{OII}. This
includes smooth toric Fano threefolds. Another case treated by
Ogata \cite{OF} is that of a surjective toric morphism
$X\to\mathbb P^1$ with connected fibres.

For pairs of line bundles, Xin \cite{Xin} proved a uniform finiteness
theorem. Fix a smooth projective toric threefold $X$. There is a
finite set of ample classes on $X$ outside which multiplication is
surjective for \emph{every} nef bundle. Moreover the dimension of
the cokernel is bounded in terms of $X$ alone. The uniformity in
the second factor is essential here. Even one exceptional ample
class would still leave infinitely many pairs to consider.

One can also fix the dimension of the space of sections instead
of the variety. Bogart, Haase, Hering, Lorenz, Nill, Paffenholz,
Rote, Santos and Schenck \cite{Small} proved finiteness up to
lattice equivalence in fixed dimension and classified the smooth
three-polytopes with at most twelve lattice points. Lundman
\cite{Lundman} extended the classification to sixteen. For a
computational approach to both normality and quadratic generation
see Bruns \cite{Bruns}. Recently Haase and Huang
\cite[Theorem~1.3]{HHu} classified all $12\,589$ smooth
three-polytopes with at most fifty lattice points. They report that
all admit regular unimodular triangulations.

For centrally symmetric smooth three-polytopes a covering by
lattice parallelepipeds and unimodular simplices yields normality
\cite{Beck}. Curtis \cite{Curtis} proved normality for smooth
polytopes combinatorially equivalent to cubes in any dimension.
For the general three-dimensional normality theorem
see the AI-assisted proof \cite[Theorem~1.3]{M} and the shorter
proof of Curtis and Liu \cite[Theorem~1]{CL}. The latter uses a variant of the width
lemma of \cite[Lemma~5.1]{M}. If $Z/2$ has lattice height at least
$5/2$ above every facet of $P$, the symmetric intersection
$P\cap(Z-P)$ has lattice width at least four \cite[Lemmas 2 and 3]{CL}. The flatness bound of Averkov,
Codenotti, Macchia and Santos \cite[Theorem~5.2]{ACMS} then gives
a lattice point. For pairs even a point far from all facets of the
sum may give an intersection of width one. Take $Q=\Delta_3$,
$P=4mQ$ and $Z=(m,m,m)$ for a positive integer $m$. The lattice
height of $Z$ above each facet of $P+Q$ is at least $m$, yet
$Q\cap(Z-P)=Q$.

In two recent preprints Zhou \cite[Theorem~1]{Zhou},
\cite[Theorem~1.1]{ZhouFour} treats the ample--ample case in
dimensions three and four, respectively. Both preprints are
accompanied by Lean developments. For an application of this
version of the question to simultaneous displacements of the facets
of a polytope in opposite directions see Crespo, Pelayo and Santos
\cite[Theorem~2.6 and the observation following its proof]{CPS}. The common fan gives a
correspondence between vertices with the same primitive edge steps.
This allows one to place boxes at matched vertices of the two
summands and to use them for lattice covering, compare
\cite[Lemma~3]{Zhou}. In the example of the blow-up above, three
vertices of $P$ correspond to the same vertex of $Q$.
We shall use the freedom to choose a different separating form at
each lattice point of the boundary of $Q$. Our proof is independent
of the recent normality, flatness and common-fan results.

\subsection{Outline of the proof}
Fix $Z\in(P+Q)\cap M$ and put $Y=Z-P$. A decomposition is precisely
a lattice point in $Q\cap Y$. We call $Z$ a \emph{missing sum} if
there is no such point. For brevity we occasionally call lattice points
\emph{sites}. We outline the proof by contradiction.

For the moment suppose $\dim Q=3$ and $P$ has lattice width at least
two. Triangulate the boundary of $Q$ using its lattice points. At each
vertex $q$ of this triangulation choose a linear form $N_q$ with
$N_q(q)>h_Y(N_q)$. Think of the forms as arrows pointing away from $Y$. Since $Q$ meets $Y$, we expect
the arrows to point in all directions. It is important here that
we can choose the arrows \emph{independently}. The precise statement
is that their linear interpolation, projected to the sphere, has
degree one (Lemma~\ref{degree-found}). The main point in proving it
is to make the triangles small in a metric dictated by $P$.
The same construction deals with all lower-dimensional $Q$.
It also shows that a missing sum must be far from every facet
of $P+Q$ (Lemma~\ref{nearboundary}).

For small $n$ we cut the two polytopes
by parallel lattice planes. If all the sections were lattice polygons,
we could hope to apply the planar result. An edge can, however, cross
a plane halfway between successive lattice points. Sections
\ref{small-widths}--\ref{six:sec:sixproof} explain how to use the
two neighbouring planes in this situation. This settles $n\le6$.

Suppose now that $n\ge7$. Take as few facet inequalities of $Y$ and
$Q$ as possible which together have no lattice solution. There are
at most eight, by parity. We show that at least five must come from
$Y$ and at least three from $Q$. The latter assertion has a short
topological proof. If two inequalities of $Q$ suffice, one can move
the whole triangulation along a lattice vector, respecting both
inequalities, until the arrows can all be chosen equal. This
contradicts the degree.

The eight inequalities can be relaxed until each contains a lattice
point on its boundary, still with none in the common interior.
These eight points represent all classes modulo two. For a related
use of lattice points in the relative interiors of facets in the
flatness problem see \cite[Section~5]{ACMS} and \cite{Liu}. In
Section~\ref{geometry} we use the degree once more to show that
a nonzero integral form of width at most ten on $P$ cannot put all eight points
on two consecutive lattice planes. This is how information about
smoothness survives after we have discarded almost all the facets.

Finally we construct an ellipsoid inside the eight half-spaces.
The idea is to choose its metric so that we can also control the
diameter and the areas of projections of $Y$. Selling reduction
then bounds the distance from the centre to the nearest lattice point
in terms of independent short linear forms.
When this estimate alone is insufficient we use the extra room
obtained by joining the ellipsoid to the eight boundary points.
For comparison, Codenotti and Santos \cite{CodS} constructed
a tetrahedron of lattice width $2+\sqrt 2$ with no lattice point
in its interior. In a recent preprint X.~Liu
\cite[Theorem~1]{Liu} proves the sharp converse. Every convex body in three-space
with no interior lattice point has lattice width at most $2+\sqrt 2$.
We need simultaneous information in several directions and prove
the covering estimates we use.

\subsection{The finite verifications}
The proof uses finite calculations with integers and rational numbers.
In a search through local configurations, every branch must either
supply the required points or contradict a necessary condition.
For estimates on real parameters we give covers by closed boxes and
prove the inequalities throughout each box. The supplementary files
contain the verifiers and their input data. They can be run with
\texttt{bash anc/all.sh}. The appendices give details of the
calculations and the proof concerning four separating forms. The optional command
\texttt{bash anc/audit/check.sh} checks several of the more delicate
calculations by a second method.
Additional independent checks are described in \texttt{anc/README.md}.
Every terminating decimal in the text denotes a rational number.

\section{Faces, triangulations and degree}\label{found}

We say that $Z$ \emph{splits} if it is a sum of lattice points
of $P$ and $Q$. We begin with a planar criterion for splitting.
In dimension three we shall see what the absence of a splitting
implies for the boundary of $Q$.

\subsection{Planar intersections}
We recall the parity argument for the integer Helly theorem
of Doignon, Bell and Scarf \cite{Doignon,Bell,Scarf}. For the
successive relaxation of the inequalities compare also Conforti and
Di Summa \cite{CDS}. We will use the argument twice. In the plane the
bound on the number of inequalities suffices. In dimension three
we will need the points produced in the proof.

\begin{lemma}\label{enlargement}
Let $f_i(x)\le b_i$ be a finite system of integral linear inequalities
in a lattice of rank $r$. Suppose the system has no lattice solution,
but deleting any one inequality gives a lattice solution. There are
integers $b'_i\ge b_i+1$ such that
\[
                        f_i(x)< b'_i\quad\text{for all }i
\]
still has no lattice solution, and for each $i$ there is a lattice
point attaining equality there and satisfying all other inequalities
strictly. These points are pairwise distinct modulo two. In particular
there are at most $2^r$ inequalities.
\end{lemma}
\begin{proof}
Start with the strict bounds $b_i+1$. Increase them one at a time,
stopping at the first level attained by a lattice point satisfying
the other strict bounds. Such a level exists by the deletion
hypothesis. Later increases preserve all the points obtained in this
way. The midpoint of any two of them satisfies every inequality
strictly and thus is not integral, proving the parity assertion.
\end{proof}

We need a variant of the planar argument of Haase, Nill, Paffenholz
and Santos \cite[Proposition~2.1 and Section~3]{HNPS}. We measure the length of a lattice segment
in units of its primitive step.

\begin{lemma}[Planar intersection]\label{wedge}
Let a lattice polygon $B$ meet a lattice polytope $A$ in its plane.
For each side line $L$ of $A$, let $D$ be the closed half-plane it
bounds containing $A$. Suppose that $B$ has a lattice point on $L$
or that $B\cap D$ contains a nontrivial lattice segment parallel to $L$.
For a segment $A$ impose this condition on both half-planes of its
line. Then $A\cap B$ contains a lattice point.
\end{lemma}
\begin{proof}
Suppose otherwise. Neither polytope contains a vertex of the other.
If $A$ is a segment, $A\cap B$ is the whole chord of $B$ on its line.
In the absence of a lattice point there, interpolation between the
two parallel segments gives a chord of length at least one, a
contradiction.

Let now $A$ be a polygon. All crossings are transverse. The sides of
$A\cap B$ alternate between the two polygons, and each is a whole
chord of the opposite polygon. Keep the inequalities defining these
sides. For a retained side of $A$ take a vertex of $B$ beyond its
line. This vertex satisfies all other retained inequalities. Indeed,
if it violated another inequality of $A$, join it to a relative
interior point of that second chord. The segment would cross the first line
outside the other half-plane, contradicting the whole chord property.
The same reasoning applies to sides of $B$. By Lemma~\ref{enlargement}
there are exactly four sides.

The two lines coming from $B$ bound a strip or a wedge containing $B$.
Both chords on the lines coming from $A$ run across it. In a wedge
take the chord farther from the apex, so its half-plane $D$ contains
the apex. In a strip take either chord. Any parallel segment in
$B\cap D$ is at most as long as this chord. Our assumption on its
line again gives a lattice point.
\end{proof}

\subsection{Compatibility and minimum width}
For a linear form $u$ its \emph{slack} on $P$ is the affine function
$u-\min_P u$. We normally use the same letter for the slacks on
$P,Q$ and $P+Q$, so that
\[
                         u(p+q)=u(p)+u(q)
\]
also holds for slacks. By a facet slack we mean the slack of the
primitive inward normal. At a smooth vertex the incident facet slacks
are lattice coordinates dual to the outgoing primitive steps.

By compatibility $P=P'+\epsilon Q$ for a real polytope $P'$ and
$\epsilon>0$. Indeed the strictly positive bends of $h_P$ across
the finitely many walls remain positive on subtracting $\epsilon h_Q$
for $\epsilon$ small. The relation holds also for the faces exposed
by any fixed form. In particular every edge of $Q$ is parallel to an
edge of $P$, since its normal cone contains a two-dimensional cone
of the refining fan. The normal fan of $P+Q$ equals that of $P$.

Every lattice point $Z$ on the boundary of $P+Q$ splits. In fact, in a facet
$F+G$ containing $Z$, apply Lemma~\ref{wedge} to $B=F$, $A=Z-G$,
where $F,G$ are the corresponding faces of $P,Q$. Each required
side of $G$ gives a parallel side of $F$ by the summand relation.
More precisely, if a linear form $u$ attains its minimum on $G$
along this side, the
minimizing side of $F$ lies in $u\le u(Z)-\min_G u$. All lattices
in affine planes are the induced ones.

Let $t$ realize the minimum width $n$ on $P$. The faces where $t$
is smallest and largest will be called the \emph{ends}. Normalize the
minimum to zero. At a bottom vertex $t$ is a sum of distinct facet
slacks. In fact each coefficient is a nonnegative integer and each
slack attains at least $n$. Similarly at the top use $n-t$. Thus an
edge step at either end changes height by at most one. These sums
of slacks also give the end heights on $P+Q$, as the corresponding
slacks there vanish simultaneously. We call the planes of constant
height horizontal. A horizontal form is a linear form on the
space parallel to these planes. We extend it arbitrarily to the
ambient space when comparing points at equal height.

If an end is a vertex then $P=n\Delta_3$ in the above coordinates.
Indeed each coordinate attains $n$, giving the three other corners.
Any compatible $Q$ is a translate of a nonnegative integral dilate
of the same simplex, by the inequalities of the fan. Splitting
amounts to distributing the coordinates. We exclude this case from
now on. If an end is an edge, say $t=x+y$ in facet slacks, the same
argument shows that the image under $(x,y)$ is $n\Delta_2$.
The three corner fibres are edges, being ends for $t,x,y$
which cannot be vertices. In particular the opposite end for $t$
contains two of these parallel edges and is a facet.

Suppose $n=1$. Take the bottom to be a facet, write $[0,H]$ for
the range on $Q$ and denote sections by subscripts. All vertices
of $P$ are on the two ends. This holds also for $Q$ by refinement.
For a generic horizontal linear form, increasing the coefficient
of height makes the maximum on $P$ pass from a bottom vertex $p$
to a top vertex along the unique edge leaving the bottom at $p$.
Write $d_p$ for its step. The corresponding change on $Q$ is from
$q$ to $q+Hd_p$, allowing $H=0$, since the fan of $P$ refines
that of $Q$. Thus for $0\le j\le H$ integral,
\[
                     (P+Q)_j=P_0+Q_j .
\]
Indeed $p+q+jd_p$ realizes the support in our horizontal direction.
Also $q+jd_p$ is integral and depends only on the maximizing vertex
$p$ of $P_0$. Hence $Q_j$ is a lattice polytope compatible with
$P_0$. Apply Lemma~\ref{wedge} as above, and use the boundary case
at height $H+1$.

\subsection{Triangulating the boundary}
Assume $n\ge2$. For a missing sum we can strictly separate each
lattice point $q$ of $Q$ from $Z-P$. To interpolate the separating
forms we shall need a triangulation with a simple property. For
the vertices $q$ of a simplex, the translates $q+P$ should have a
common point. Equivalently, the negative of the simplex should fit
in $P$ by translation. On a face of $Q$ we will need to control
where this translate lies.

First consider a lattice polygon in a plane. Fix a finite set of at least
six primitive vectors, symmetric about zero and containing the
primitive steps of the sides. We claim that there is a triangulation on all lattice points
whose edge vectors belong to the convex hull of this set.

Complete the rays to a smooth symmetric fan using only vectors in
this hull. Indeed in a nonsmooth sector with generators $a,b$,
the triangle $0,a,b$ contains another lattice point by Pick's
theorem. Inserting its ray decreases the determinants. Assign
height $p+q$ to $pa+qb$ in a smooth sector, $p,q\ge0$. Minimize
the sum of the edge heights over all triangulations on the lattice
points. All triangles are unimodular.

If an edge of largest height has height greater than one it is
internal. In sector coordinates write its endpoints as $0,e$,
where $e=(p,q)$ and $p,q>0$. Write $c,d$ for the opposite vertices
of the two triangles. Then
\[
                  \det(e,c)=1,\qquad \det(e,d)=-1
\]
after interchanging them if necessary. Each of $c,d,e-c,e-d$
has coordinates of one weak sign, since opposite strict signs would
give determinant of absolute value at least $p+q$. A negative
coordinate would make the complementary edge longer in height.
Thus $c$ and $e-d$ lie in $[0,p]\times[0,q]$, away from $0,e$.
They differ by an integral multiple of $e$, so $c+d=e$.

Flip the diagonal of this parallelogram. If $p+q>2$, the equality
$|\det(e,c-d)|=2$ again forces coordinates of one weak sign.
The new height is smaller, since equality would require $c,d$ to
have disjoint supports, forcing $p=q=1$. In this last case the
new direction $(1,-1)$ is a ray of the fan. Indeed the fourth
quadrant is subdivided by symmetry and the number of rays. Expressing
$(1,-1)$ strictly inside a smooth sector there would require both
coordinate axes as its generators. The new height is therefore one,
proving the claim.

Triangulate the boundary of $Q$ if $\dim Q=3$, and all of $Q$ otherwise.
A segment is subdivided at its lattice points. We call the resulting
triangulation the \emph{mesh}. On a facet $G$ of
a three-dimensional $Q$ use the signed primitive steps of the
corresponding facet $F$ of $P$. If there are only four, the two
polygons are rectangles in a lattice basis. Triangulate the unit
squares, leaving the choice of diagonal open. For $\dim Q=2$
use the signed steps of $Q$ itself, which occur on both corresponding
facets of $P$. In the case of just four
signed vectors forming two primitive pairs, use unit squares if
the two directions form a lattice basis. Otherwise insert a primitive
ray and its negative as in the proof above, giving six vectors
in the same convex hull. All choices agree on
common edges by primitive subdivision.

\begin{lemma}\label{simplex-fit}
Let $G,F$ be faces of $Q,P$ minimizing the same nonzero linear
form. The negative of any mesh simplex in $G$ translates into $F$,
with one possible exception. For $F$ a unimodular triangle we may
instead use the section one primitive unit inward.
\end{lemma}
\begin{proof}
For $\dim G\le1$ this follows from the summand relation and
integrality. Otherwise it suffices to treat the triangles in $G$.
Suppose $F$ has width greater than
one in its plane. Every primitive side step is parallel to a chord of length at
least two in $F$. Indeed take the side at height zero with left
endpoint the origin and use the transverse step there as second
axis. The two first transverse steps give a chord at height one.
If the original length and the new length were both at most one,
the two end supports would give width at most one in the first
coordinate. Thus the signed hull lies in $(F-F)/2$. For two sides
of a triangle through a vertex take the corresponding translated
segments in $F/2$ and add them, using the axes in the unit square
case. The resulting parallelogram contains the required translate.

If $F$ is a unimodular triangle, the three neighbouring facet slacks
sum to $1+at$ at inward height $t$, with $a\ge1$ since $n\ge2$.
The three primitive steps leaving $F$ give a translate of
$(1+a)F$ at height one, which suffices by the same construction.

A smooth polygon of width one with a singleton end is a unimodular
triangle by smoothness at the apex. Otherwise shear the rows to
$[0,m+k]$ and $[0,m]$ at levels zero and one with $m\ge1$, $k\ge0$.
For $k=0$ the unit square suffices. Conversely, if $G$ uses the square
triangulation, both pairs of opposite sides occur on $F$ by the
summand relation, giving $k=0$. For $k>0$ the vectors of the signed
hull have vertical component of absolute value at most one, and those
of rise one have horizontal component in $[-k,0]$. Place the upper
row of the reflected mesh triangle starting at zero. It has length
at most one by unimodularity. Its lower row lies in $[0,k]$.
\end{proof}

\begin{lemma}[Degree]\label{degree-found}
If $n\ge2$ and $Z$ is missing, then $\dim Q=3$. Assign to every
boundary mesh vertex $q$ any form $N_q$ such that
\[
                         N_q(q)>h_{Z-P}(N_q).
\]
Affine interpolation on each triangle followed by normalization to
the unit sphere gives a map of degree one.
\end{lemma}
\begin{proof}
In any dimension of $Q$ the labels exist by separation. Write $N$
for their affine interpolation. We claim that $N(x)$ never vanishes
and cannot attain its minimum on $Q$ at $x$. Indeed, let $\sigma$
be the simplex containing $x$ in its relative interior. If $N(x)$
is nonzero and minimized at $x$, its minimizing face contains $\sigma$.
Apply Lemma~\ref{simplex-fit} to find
\[
        c\in\bigcap_{q\text{ vertex of }\sigma}(q+P),
                 \qquad N(x)(c)\le N(x)(Z).
\]
The inequality holds even in the exceptional case, since $Z$ is
interior and hence at least one primitive unit from the corresponding
facet of $P+Q$. For $N(x)=0$ we need only the common point, given
again by the lemma using a supporting face. But $N_q(c)>N_q(Z)$ at
all vertices of $\sigma$, a contradiction.

Identify forms with vectors using an inner product. Write $\Pi_Q$
for nearest point projection and put
\[
                     v(x)=x-\Pi_Q(x-N(x)).
\]
By the claim $v$ never vanishes. For $\dim Q<3$ this contradicts
Brouwer's fixed point theorem applied to $x\mapsto x-v(x)$ on $Q$.
Otherwise $\langle N(x),v(x)\rangle\ge\|v(x)\|^2$ by projection.
Take an interior point $o$ of $Q$. An outward supporting normal at
$x$ is nonnegative on $v(x)$ and positive on $x-o$. Thus the straight
homotopies from $N(x)$ to $v(x)$ and then to $x-o$ avoid zero.
Radial projection has degree one.
\end{proof}

\subsection{Local computation at smooth vertices}\label{local-steps}
So far we have used that a simplex of the mesh fits in $P$ after
translation and reflection. Later we need room to move that simplex
inside $P$. The requisite estimate and the assertions about integer
sections in Section~\ref{small-widths} use one local computation.
We describe its mathematical basis here. Further details for the
verification are in Sections~\ref{mesh-check} and~\ref{layer-check}.

Starting at a smooth vertex we record lattice points of $P$ and
facet slacks forced by the information so far. A negative slack
or four facets through a point is impossible. Three through a point
must have unimodular gradients, in which case we add the three
neighbouring points obtained by taking the dual unit steps. For every positive dependence of two to four gradients tested,
the same combination of slacks is a constant. Its quotient by
each participating coefficient bounds the corresponding width from
above, and must be at least $n$. When both ends of every
integral direction of width exactly the lower bound are facets, equality
is impossible with three or more distinct terms.
The maximizing facet of one slack would lie on two others.
The computations can restrict these tests to minimal dependences,
found by signed minors.

At a known vertex $p$ with slacks $f,g,h$ and dual steps $d,e,u$, let
$q=p+md$ be the furthest known site on $g=h=0$. Either $q+d$ belongs
to $P$, or the next facet slack is
\[
                  m-f+A g+B h
\]
for integers $A,B$, by smoothness at $q$. The latter case forces
$q+e+A d$ and $q+u+B d$. Start $A$ at the largest of $-m$ and the
ceilings of the ratios $(f(v)-m)/g(v)$ on known sites $v$ with $h(v)=0$
and $g(v)>0$. Treat $B$ symmetrically.
There is no need for an upper bound on $A,B$. In fact, for
$-m\le a\le A$,
\[
                     q+e+a d\in [p+e,q+e+A d].
\]
Thus we can treat all $A$ above a chosen threshold together,
retaining just the point at the threshold. Similarly for $B$.
Unless both coefficients are fixed we omit the new facet.
This gives a finite list of alternatives covering every continuation
of the edge.

One may branch on any edge with a complete list, and pass over edges
with an already known endpoint, an unproductive alternative or an
incomplete list. A check succeeds only if some complete list has all
children excluded, or a valid certificate is already available in
the record. Exhaustion of a search limit is never an exclusion.
The ancillary programs use integer calculations with overflow checks,
including homogeneous coordinates for rational polygons.

\begin{lemma}[Size of the triangulation]\label{mesh}
Suppose $Q$ is three-dimensional. For the indicated widths
the triangulation above may be chosen so that every primitive edge
step of $P$ and every triangle side are in $\mu(P-P)$, and every triangle
of either sign translates into $\rho P$.
\[
\begin{array}{c|cc}
     &\mu&\rho\\ \hline
 n\ge6 &3/7&3/5\\
 n\ge7,\ \text{both ends facets for every integral form of width seven}
       &3/7&4/7
\end{array}
\]
The size bounds also apply when taking $Q=P$, since they depend
only on the fan and on $P$. For $n=5$ the first row holds for primitive steps and triangle fits,
without a claim on rectangle diagonals.
\end{lemma}
\begin{proof}
Write $\|\cdot\|$ for the norm with unit ball $P-P$. Its reciprocal on a primitive
vector is the longest chord in that direction, in primitive units.

\emph{Primitive steps.}
Put an edge on the first axis in smooth coordinates $x,y,z$. For
length $m$ the opposite support has $x\le m+ay+bz$ with integral
$a,b$. The first steps at its ends give chord lengths $m+a,m+b$.
If $m,m+a,m+b\le2$, width forces a positive coefficient and hence,
after interchanging axes, $m=a=1$, $b\in\{-1,0,1\}$. These three
cases give the primitive step tests of Section~\ref{mesh-check},
which give a chord of length at least $7/3$. In general an edge of
length $m<n$ gives a chord of length at least $m+1$.

\emph{Rectangles.}
In smooth coordinates their supports give
\[
 z\ge0,\qquad 0\le x\le m+az,\qquad 0\le y\le k+bz .
\]
At $z=1$ the whole rectangle occurs by the first steps. Both lengths
are at least two, with equality only from original length and slope
one, by the widths of $x,y$ and nonnegativity of both lengths at $z=n$. The triangle assertion follows with $\rho=1/2$.
For $n\ge6$ we need a chord of length $7/3$ in one diagonal direction. If both lengths at one are at least
three we are done. If both are two use the square test in Section~\ref{mesh-check}.
Otherwise $m=a=1$, $k+b\ge3$ up to interchange. Write
$T=z-1$, $X=x$, $X'=2+T-x$, $L=k+bz$. At $T=1,2$ we have
$L\ge4,3$ respectively.
This follows directly by considering $b>0,b=0,b<0$.

At each corner of the rectangle at $T=0$ let $Y_0=y$ or $L-y$ vanish.
On the left the edge from $z=0$ continues to $T=1$ or has new
support $T\le\alpha X+\beta Y_0$ with nonnegative integral coefficients.
Use $X'$ on the right. Call the left or right side constrained if $\beta=0$ at one
end, hence at both. Then $\alpha\ge2$, since $\alpha\le1$ gives $0\le X'\le2$ on the
left or $0\le X\le2$ on the right. The outgoing steps give the full interval $[0,L]$ at
$X=T/\alpha$ on the left or $X'=T/\alpha$ on the right, $0\le T\le\alpha$. On an unconstrained side zero
slack at $T=1$ is available within one unit of each end in $y$,
by taking a fraction of a step when $\beta>0$. With neither side constrained we thus have a $3$ by $2$
rectangle, which averaged with the first gives a square of side
$5/2$. With just one constrained we have separation $3-1/\alpha$
with vertical displacements up to three in either sign.

If both are constrained write $\alpha,\alpha'$ for their coefficients. The pair $(2,2)$ gives the impossible strip
$0\le 2X-T\le4$. At $T=2$ the separation $4-2/\alpha-2/\alpha'$
is at least $7/3$. Since $L\ge3$, a square of side $7/3$ fits.

\emph{All other facets.}
Every side has norm at most $\mu$ by the signed hull construction.
If the triangle has vertices $q_i$, then for any point $p$ it fits,
with either sign, in $(\sum_i\|q_i-p\|)P$. Indeed add translates
of the segments from zero to $\pm(q_i-p)$. Put the triangle at $0,e_1,e_2$ in its lattice. A vector
$v=ie+jf$ in the sector between consecutive signed triangle steps
$e,f$ has $i,j\ge0$. Using $p=v/(i+j)$ on the edge of the translated
or reflected triangle $0,e,f$ gives a dilate of factor at most
$\mu+\|v\|/(i+j)$. Thus failure of fit requires
\[
       \|v\|>(\rho-\mu)(i+j)\qquad(v\ne0).
\]
For a primitive step of the corresponding facet of $P$,
$i+j\le 2$ in either row, and there is at most one line with $i+j=2$.
Two such medians would give
distances from the centroid at most $\mu/3,\mu/3,2\mu/3$ by the triangle
inequality, which suffice. The reciprocal inequalities above and
the extra unit for lengths below the minimum width bound the original
integral edge lengths by five on the triangle lines and two on the
median. Indeed the reciprocal norms are strictly below $35/6,35/12$
in row one and $7,7/2$ in row two. In particular a length six
in row two would give a chord of length at least seven. The corresponding
bounds on the lifted lengths one unit above the facet are six
and three. Section~\ref{mesh-check} enumerates these polygons and
their first lifts, then applies the local calculation above. In all
cases the chord bounds obtained from failure of fit are contradicted
or both signs of the triangle fit in the required dilate.
\end{proof}

\section{Integer sections at small width}\label{small-widths}

Fix a primitive height $t$, normalized separately on the summands
to have minimum zero. Write $P_i,Q_j$ for their real sections at
heights $i,j$ and put
\[
 X_i=\operatorname{conv}(P_i\cap M),\qquad
 V_j=\operatorname{conv}(Q_j\cap M),\qquad s=t(Z).
\]
Our aim is to find $i+j=s$ with $Z\in X_i+V_j$ and apply the
planar intersection lemma. Two difficulties arise. A real section
may have nonintegral vertices, and the two planar normal fans need
no longer satisfy the refinement condition. We start at a facet. The first section illustrates how to deal with
the second difficulty. Farther in, the degree gives a uniform estimate.

\begin{lemma}\label{nearboundary}
For $n\ge2$ every missing sum has primitive facet slacks at least two,
and for $n\ge5$ they are at least three. In fact for the widths and
factors $\rho$ of Lemma~\ref{mesh}, including $n=5$, we have
\begin{equation}\label{sumdepth}
         h_{P+Q}(f)-f(Z)>(1-\rho)w_f(P)
                        \qquad(0\ne f\in (M_{\mathbb R})^*).
\end{equation}
For these same $\rho$ and any labelling as in Lemma~\ref{degree-found}
there is a mesh triangle whose three labels are independent and
generate $f$ with nonnegative coefficients. Every vertex $q$ of this
triangle satisfies
\begin{equation}\label{directional}
               f(q)>\min_Y f+(1-\rho)w_f(Y).
\end{equation}
\end{lemma}
\begin{proof}
Suppose a facet slack of $Z$ is one, and take this slack as
height $t$. The first section $P_1$ is integral, since every edge
crossing it from below has primitive rise one. Moreover
\[
                            (P+Q)_1=P_1+Q_0 .
\]
Indeed for a horizontal form take a maximizing vertex on $P_0$
and use its facet slacks $(t,b,c)$ as coordinates. The form is a
nonnegative combination of the horizontal parts of $-b,-c$.
Both slacks vanish at the first point $(1,0,0)$ above our vertex,
and simultaneously at a point of $Q_0$ by compatibility. This gives
the desired equality of supports.

A side of $Z-Q_0$ imposes $c\le c(Z)$ for such a slack $c$, since
$P_0$ has a positive multiple of $Q_0$ as a summand. For a segment take both
orientations. The two endpoints of the bottom edge on $c=0$ give
points of $P_1$ by their departing steps. If these coincide at $v$, the two distinct edges
of the facet $c=0$ meet there. Thus $v$ is a vertex with two descending steps $d_1,d_2$ in $c=0$ and
a third step $u$ of rise $r>0$ increasing $c$ by one. The two
primitive steps of the integral section at $v$ are $u+r d_1,u+r d_2$.
Thus $P_1$ always has a nontrivial lattice segment at constant
$c\le1\le c(Z)$. Apply Lemma~\ref{wedge}.

For~\eqref{directional}, first take a direction outside all spans of
pairs of labels. By Lemma~\ref{degree-found} the interpolated labels
on some triangle contain a positive multiple of this direction.
The three labels are necessarily independent. Approach any given $f$
by such directions and pass to a fixed triangle. Its closed positive
cone contains $f$.
The triangle lies in $a+\rho Y$ for some
$a$, where $Y=Z-P$. Take $v$ maximizing $f$ on $(1-\rho)Y$.
For each vertex $q$ we have $q-a+v\in Y$, hence
$N_q(a-v)>0$ by strict separation. It follows that $f(a)>f(v)$.
Consequently
\[
 h_Q(f)\ge f(q)>(1-\rho)h_Y(f)+\rho\min_Y f .
\]
This proves~\eqref{directional}. Substituting $Y=Z-P$ gives
\eqref{sumdepth}. For a primitive facet normal
the right hand side of~\eqref{sumdepth} is at least two if $n\ge5$.
\end{proof}

\subsection{Integer points near an edge}
Henceforth take $t$ to be a minimum width direction, with ranges
$[0,n],[0,H]$ on $P,Q$, and again put $s=t(Z)$. We assume $2\le n\le6$. For $n=6$ assume
for now that both ends are facets. By Lemma~\ref{degree-found} we
may assume $\dim Q=3$.

The height of a primitive edge step of either summand is at most
two in absolute value. For $n=5,6$ this follows from
Lemma~\ref{mesh}, since $3n/7<3$. For $n\le4$ a step at either
end of $P$ changes height by at most one, leaving at most two
between interior levels. Every edge direction of $Q$ occurs on $P$.
Call an edge of absolute primitive rise two a \emph{jump}.
A jump of $P$ avoids both ends. The only possible nonintegral
vertices of $Q_j$ are midpoints of primitive segments on jumps.

To apply Lemma~\ref{wedge} we will consider half-planes $f\le m$
in the plane of $X_i$. For an integral affine function $f$ with
nonconstant restriction to this plane, let $W_i(f,d)$ denote the
following condition.
\begin{itemize}
\item $X_i$ contains a nontrivial lattice segment of constant $f$.
\item For every $m\ge d$ attained by $f$ on the affine lattice of
height $i$, if $X_i$ meets $f\le m$, it has either such a segment
in $f\le m$ or a lattice point on $f=m$.
\end{itemize}
The next lemma collects the local properties of $P$ that we need.
Part~1 is the analogue of the two observations used in
Lemma~\ref{nearboundary}. Part~2 accounts for the new sides that
may appear on passing from $Q_j$ to $V_j$. Part~3 allows us to
pass from one section to the next. The last two assertions are
needed at width six.

\begin{lemma}[Local section tests]\label{local-sections}
Use the following choices of $n,i,d$. Here $d$ bounds the facet
slacks of a missing sum from below by Lemma~\ref{nearboundary}.
\[
\begin{array}{c|c|c|l}
 n&i&d&\text{end restrictions}\\ \hline
 2,3&1&2&\\
 4&1,2&2&\text{bottom a facet for }i=1\\
 5&2,3&3&\\
 6&3&3&\text{both facets}
\end{array}
\]
At the lower vertex of a nonhorizontal edge of $P$ use slack coordinates
$a,b,c$, with $a$ along the edge. Write
$t=k+ra+\beta b+\gamma c$.
\begin{enumerate}
\item We have $W_i(c,d)$. If $|2i-n|\le1$ or the edge is a jump,
then $X_i$ has a lattice point with $b,c\le d$.
\item Suppose the edge is a jump. For odd $\beta,\gamma$ we have
$W_i(b+c,0)$. For even $\beta$, or if $c=0$ contains a second
parallel jump, we have $W_i(c,0)$.
\item Suppose the edge is a jump and $\beta$ is odd.
For $(n,i)=(4,1),(5,2),(6,2)$, with $d$ and the end restrictions
as in the row for $n$,
there are lattice points $p_i,p_{i+1}$ of $P$ at the indicated levels
such that
\[
 c(p_i)=c(p_{i+1})\le d,\qquad b(p_{i+1})-b(p_i)=-1.
\]
At $(6,2)$ one must allow the following alternative. The two
sites have equal $c=4$ and the same difference in $b$, and $X_3$
also contains sites at $(b,c)=(0,2),(0,4)$.
\item When $n=6$, for each jump there is a site of $X_2$ with
$b,c\le1$. If $\beta$ is even then $W_2(c,3)$ holds. If $\beta$
is odd and $c=0$ contains two distinct jumps, $X_2$ contains a
nontrivial lattice segment of constant $c\le1$.
\item For $n=6$ and a jump put $e=\gcd(2,\beta)$. If $e=2$
or $c=0$ contains a second parallel jump, $X_2$ contains lattice
sites $p,p'$ with
\[
  c(p)<c(p')\le e+1,\qquad b(p')-b(p)<e.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
These are local assertions of the kind discussed in
Section~\ref{local-steps}. There are only finitely many starting
heights $k$ and increments $r,\beta,\gamma$. For each choice
we continue at smooth vertices until the convex hull of the
recorded lattice points contains the required points in the
specified sections, or a necessary condition fails. The complete
verification, including the treatment of parallel jumps, is in
Section~\ref{layer-check}.
\end{proof}

\subsection{Passing to lattice hulls}
Let $n,i$ be as in the table of Lemma~\ref{local-sections} and
$0\le j=s-i\le H$. Suppose first that $|2i-n|\le1$, i.e.\ $i$ is
as close to the middle of $P$ as possible.
If $Z$ is missing and a horizontal linear form $u$ attains its
maximum on $Q_j$ at a lattice point, then
\begin{equation}\label{section-support}
                    h_{X_i+V_j}(u)\ge u(Z).
\end{equation}
Indeed, as a function of height, the maximum of $u$ on a real
section of $Q$ is concave and affine on each unit interval. The
latter follows since all vertices of a unit slab lie on its ends.
Subtract the slope on an interval adjacent to $j$ times $t$.
The resulting form supports $Q$ on a face spanning the interval,
so the corresponding face of $P$ contains a nonhorizontal edge.
Write the form as a nonnegative combination of the outward
normals of that edge. The corresponding slacks on $Q$ vanish at
the chosen maximizer for every term with positive coefficient.
Now apply part~1 of Lemma~\ref{local-sections} and the slack bound
on $Z$, cancelling the height term on both sides.

\begin{lemma}\label{integer-sections}
For every choice in the table, membership of
$Z$ in $X_i+V_j$ implies that $Z$ splits.
\end{lemma}
\begin{proof}
Suppose $Z$ is missing. We check the hypotheses of
Lemma~\ref{wedge} for $X_i,Z-V_j$.
Consider an inward side normal of $V_j$, taking both orientations
for a segment. If it has an integral minimizer on $Q_j$, then
the side lies on the corresponding support of $Q_j$. A defining
facet inequality of $Q$ induces this support. Indeed at a relative
interior point of the side some nonconstant inequality restricts
to its line with this orientation, including when $Q_j$ is a segment.
The corresponding facet of $P$ contains a nonhorizontal edge.
Writing $c$ for its slack, we have to consider $c\le c(Z)$.
Part~1 of Lemma~\ref{local-sections} suffices.

Otherwise a minimizing vertex $q$ of $Q_j$ is the midpoint of a
primitive segment on a jump of $Q$. Restriction to the horizontal
plane identifies the annihilator of the jump step with the real
space of horizontal forms, carrying the inward normal cone of the
jump onto the inward cone at $q$. Subdivide the former cone by
the fan of $P$, using inward normals throughout. Each two-dimensional
cone of this subdivision comes from a parallel jump of $P$, with
slacks $b,c$ as in Lemma~\ref{local-sections}. Taking differences in the equation for $t$ shows that the
horizontal difference lattice in coordinates $b,c$ is
\[
              \{(b,c)\in\mathbb Z^2:\ \beta b+\gamma c
                                      \equiv0\pmod 2\}.
\]
Thus if one coefficient is even, the primitive forms on the
two restricted rays give a basis of the horizontal dual lattice. If both
are odd, insert $(b+c)/2$ to obtain bases on consecutive rays.

We claim that the desired normal is on this list. Otherwise it lies
strictly between consecutive forms $v,w$. Use them as coordinates
measured from $q$. On the two lattice endpoints of the minimizing
side one coordinate increases and the other decreases. Taking their
coordinatewise minimum gives a lattice point since $v,w$ form a
basis. This point lies in the triangle of the endpoints with $q$.
Indeed its coordinates are nonnegative, its direction lies between
theirs, and its objective value is strictly smaller. This contradicts
minimality on $V_j$.

For an inserted ray use $W_i(b+c,0)$. For an original ray, say $c$,
part~2 of Lemma~\ref{local-sections} again suffices if $\beta$ is even
or the ray is internal, since an internal ray gives two parallel
jumps in the same facet. In both applications the cutting level on
$X_i$ is attained on its affine lattice by subtracting an endpoint
of the side from $Z$, and is nonnegative since $X_i$ meets the
half-plane.

It remains to exclude an outer ray $c$ with $\beta$ odd. In the
facet of $Q$ on $c=0$ the two edges leaving the ends of the jump
increase $b$ by positive integers. If one such primitive step
increases $b$ by $l$, its height change has absolute value at most
$l$, by parity for $l=1$ and the step bound otherwise. Taking a
fraction $1/l$ of each step gives points at $b=1$ bracketing
height $j$. Their segment contains a lattice point at that height.
Indeed relative to an endpoint of the primitive segment through
$q$, the change in height is odd and $b$ has increased by one.
This contradicts the absence of an integral minimizer.

If $X_i$ is a segment, all tested normals vanish along it by the
segment condition in $W_i$, so $V_j$ is a point or a parallel
segment. Integral intervals suffice. A point in either role is
immediate.
\end{proof}

\subsection{Adjacent sections}
For a fractional vertex $w$ of $Q_j$ denote by $w^+,w^-$ the
lattice points one level above and below it on its jump. We can
now explain why two choices of section suffice at widths four
and five. If a direction separates $Z$ from $X_2+V_{s-2}$
at width four, or $X_3+V_{s-3}$ at width five,
the corresponding section of $Q$ must have a fractional maximizer. Moving the section one level up makes this point
integral. The issue is that a different direction might separate
in the new section.

\begin{lemma}\label{arc}
Suppose $(n,i)=(4,1),(5,2)$ or $(6,2)$, with the bottom a facet
at width four and both ends facets at width six. Let $Z$ be missing
and $0\le j=s-i-1<H$. Then
\[
  Z\notin X_{i+1}+V_j\quad\Longrightarrow\quad
  Z\in X_i+V_{j+1}.
\]
\end{lemma}
\begin{proof}
Suppose that $Z$ is outside both sums. Choose generic horizontal
forms $u,u'$ strictly larger at $Z$ than on the first and second
sums respectively, and not opposite to each other. For an empty
sum the condition is vacuous. The maximum of $u$ on $Q_j$ is
attained at a fractional vertex by~\eqref{section-support}.

The maximizing vertex of $u'$ on $Q_j$ must be integral.
If it were fractional, say $w$, lift $u'$ to annihilate the jump
and choose a corresponding smooth pair $b,c$ as in
Lemma~\ref{integer-sections}. Both slacks on $Q$ vanish at $w^+$.
Part~1 or, at width six, part~4 of Lemma~\ref{local-sections}
gives a lattice point $p_i$ of $X_i$ with $b,c$ at most the
respective target slacks. It follows that
$u'(p_i+w^+)\ge u'(Z)$, a contradiction.

Rotate from $u$ to $u'$ along the arc of positive combinations.
At the first change from a fractional vertex $w$ to an integral
one the maximizing side lies on a facet $c=0$ of $Q$. Take
the adjacent smooth pair $b,c$ through the jump at $w$, so $b(w)=0$.
In this facet $\beta$ must be odd, since the side contains a
lattice point of height $j$ and $w^+$ has height $j+1$.
Thus $b$ is odd at the new maximizing vertex. In particular the
point $w_1$ at $b=1$ lies on the side and is integral.
Use the pair $p_i,p_{i+1}$ from part~3 of
Lemma~\ref{local-sections}. Equality of height and both slacks gives
\[
                    p_{i+1}+w_1=p_i+w^+ .
\]
This point belongs to both sums. At the change the objective is a
positive multiple of $-c$ on the section, up to a constant. Thus
strict separation forces the common point to have $c>c(Z)$.

Only the exceptional alternative with $c=4$, $c(Z)=3$ remains.
Take the midpoint $p\in X_3$ at $(b,c)=(0,3)$ from the two
additional points there. Write $u=-A c-B b$ up to a constant.
We have $B>0$, since just before the change the arc lies on
the side of $-c$ containing $-b$ and its length is less than
a half-turn. But $p+w_1$ has $c=3$ and $b=1$, while $b(Z)\ge3$.
This contradicts strict separation by $u$.
\end{proof}

\begin{proposition}\label{small-closed}
All targets split for $n\le5$.
\end{proposition}
\begin{proof}
It remains to exclude a missing sum for $2\le n\le5$. For the
slack bound $d$ in the table, $d\le s\le n+H-d$ by the description
of end heights as sums of primitive slacks. For $n=2,3$ we have
$s-1\in[0,H]$ and $Q_{s-1}$ is integral since there are no jumps.
Thus~\eqref{section-support} gives $Z\in X_1+V_{s-1}$, impossible
by Lemma~\ref{integer-sections}.

For $n=4,5$ take the bottom to be a facet, and $i=1,2$ respectively.
Then $0\le j=s-i-1\le H$. If $j=H$, \eqref{section-support}
gives $Z\in X_{i+1}+V_H$ since $Q_H$ is integral. Otherwise
Lemma~\ref{arc} gives membership in one of the two sums. Both
cases contradict Lemma~\ref{integer-sections}.
\end{proof}

\section{Projections onto a triangle}\label{sec:tri}

Two widths require a closer look. At width six we still have to
compare neighbouring sections. At width seven we need only show
that a minimum direction has two facet ends. This improves the
triangle bound to $4/7$, leaving precisely the $3/7$ needed to
sweep the boundary in Section~\ref{geometry}.

Suppose that an edge of $P$ is an extremal face for a direction of
minimum width $n$. As we saw in Section~\ref{found}, either $P$ is a
dilated unimodular simplex, or it projects onto $n\Delta_2$ with an edge
over each vertex. In the latter case we shall use the three edges to
compare heights over the whole triangle.

\begin{proposition}\label{pr:triangle}
For $n=6,7$ every target splits in the case of this triangular projection.
In particular, for a missing sum of either width, every direction of
minimum width exposes facets at both ends.
\end{proposition}
\begin{proof}
Suppose $Z$ is missing. Write the base of $P$ as
\[
           x_1+x_2+x_3=n,\qquad x_i\ge0
\]
and complete $x_1,x_2$ to lattice coordinates by a vertical
coordinate. On a dilate by $\lambda$ we use
$x_3=\lambda n-x_1-x_2$, so addition of points adds all three
coordinates. Let $A$ interpolate affinely the lower endpoints
of the three corner fibres. As each of them has length at least one,
convexity gives
\[
                  [A(x),A(x)+1]\subset P_x
\]
for the fibre over every point $x$ of the base.

Put $R=Z-Q$. Its projection in the same plane is given by $x_i\le z_i$,
where $z_i\ge3$ are the respective facet slacks of $Z$.
Indeed, the three sectors of the horizontal dual plane are normal
cones of the three vertical edges of $P$. The support function of
$Q$ is linear on each, and its projection has dimension two by
Lemma~\ref{degree-found}. The slack bounds follow from
Lemma~\ref{nearboundary}. Thus both projections contain
\[
                 C=\{x_1+x_2+x_3=n,\ x_i\ge2\}.
\]
It is a point for $n=6$ and a unimodular triangle for $n=7$.

A lattice point of $R$ projecting into the base is either above or
below $P$. Give it sign $+$ or $-$ accordingly. A triangle whose
vertices have the same sign lies strictly above $A+1$ or strictly
below $A$, respectively. Two such triangles, or single points, must
have the same sign if their projections share a lattice point.
Otherwise the fibre of $R$ there would contain the displayed unit
interval and $Z$ would split.

\smallskip
\noindent\emph{Where both signs are needed.}
Reflect the triangulation of $\partial Q$ to $\partial R$ and take
strict separating forms pointing away from $P$. Their vertical
components have the indicated signs over the base.
At every vertex projecting outside $C$ choose one index $i$ with
$x_i\le1$ and provisionally use the negative of the linear part of
$x_i$. Mark any triangle receiving all three indices. Restore the
original forms at every vertex of a marked triangle.

The resulting map still has degree one. Indeed, the original one
has degree one by Lemma~\ref{degree-found}, reflecting both the
boundary and the forms. By Lemma~\ref{mesh} each triangle lies in
$\ell+\rho P$, where $\rho=3/5$. Use the coordinates for scale
$1-\rho$ on $\ell$, so $\sum_i\ell_i=(1-\rho)n>2$. At most two indices remain
in use on the triangle, with $\ell_i\le1$ for each. Choose
$v\in(1-\rho)P$ with $v_i>\ell_i$ for these indices. This is possible
since the projection is the full scaled triangle. All forms, old
and new, are positive on $\ell-v$, the original ones because the
triangle lies in $\ell-v+P$. Thus the straight homotopy avoids zero.
By surjectivity both signs must occur among the vertices over $C$
and those of the marked triangles.

\smallskip
\noindent\emph{Comparing signs along an edge.}
Let $a,b$ be the projections of the endpoints of a triangulation edge,
both in the base. Put $d(a,b)=\max_i|a_i-b_i|$, the sum of the
positive entries of $a-b$. The signs agree if
\begin{equation}\label{eq:good}
                 \min_i\min(a_i,b_i)+d(a,b)\ge3.
\end{equation}
In fact, the spatial difference of the endpoints is realized by two
points of $(3/7)P$ by Lemma~\ref{mesh}. Their projections are the
positive and negative parts of $a-b$ plus a common nonnegative vector
of sum $3n/7-d(a,b)$. By~\eqref{eq:good} it is bounded by the
coordinatewise minimum of $a,b$. Hence we can add the same point of
$(4/7)P$ to both to obtain points of $P$ over $a,b$. The original
endpoints are obtained by a common vertical translation, as desired.

On a marked triangle each coordinate minimum is one. Indeed each
is at most one, and their sum is at least $\sum_i \ell_i>2$. Each
coordinate varies by at most $\lfloor3n/7\rfloor=n-4$. Thus no
vertex has two entries equal to one, and the three minima occur
at three distinct vertices. At most one edge fails~\eqref{eq:good}, since failure
requires the exchange $(1,2,n-3)\leftrightarrow(2,1,n-3)$ up to
permutation. Thus the sign is constant. The projection also contains
a lattice point of $C$. Opposite a vertex $(1,2,n-3)$, the side
meets $x_2=2$ at $x_1\ge2$. Joining this point to the vertex gives
$(2,2,n-4)$ in the triangle. If there is no such vertex up to
permutation, $n=7$ and the three vertices are permutations of
$(1,3,3)$. A midpoint works. For $n=6$ we are done, since $C$ is
a single lattice point.

\smallskip
\noindent\emph{The sign over $C$ at width seven.}
Let $\Gamma$ be the graph of the lower endpoints of the fibres of
$R$. Consider the triangles on $\Gamma$ whose projected interiors
meet the relative interior of $C$. All vertices project
into the base since every coordinate exceeds two somewhere and
varies by at most three. Suppose two projected edges $pq,pr$ fail
\eqref{eq:good}, with indices $i,j$ realizing the respective minima.
Thus $p_i,q_i\le2$ and $p_j,r_j\le2$. The indices must differ, as
otherwise the triangle misses the relative interior of $C$. Summing
positive increments on $pq$ gives
\[
       q_i+q_j\le p_j+\min(p_i,q_i)+d(p,q)\le4.
\]
Likewise $r_i+r_j\le4$. Together with $p_i+p_j\le4$ this is again
impossible.

Thus each of these triangles has constant sign. They cover $\Gamma$ over $C$ by taking closures from its relative interior,
which lies in the interior of the projection of $R$. By continuity
and connectedness the whole graph over $C$ is strictly above $A+1$
or strictly below $A$. Every marked triangle and every vertex over
$C$ agrees with this sign by comparison over a lattice point of $C$.
This contradicts the degree argument.
\end{proof}

\section{Width six with two end facets}\label{six:sec:sixproof}

Suppose there is a missing sum $Z$ at width six. By
Proposition~\ref{pr:triangle} both ends are facets. We return to
the sections of Section~\ref{small-widths}. Consider the three ways
of distributing the height $s$ of $Z$ given by
\[
       (2,j+1),\quad (3,j),\quad (4,j-1),\qquad j=s-3.
\]
Write $B_i=Z-X_i$, $\widehat B_i=Z-P_i$.
Recall that $X_i,V_j$ are the lattice hulls of $P_i,Q_j$, respectively.
The key point is that a strict separation of $B_3$ and $V_j$ in the
middle plane forces \emph{intersections} in both neighbouring planes.
We will see how to use smoothness at the edges crossing these planes
to rule out such a configuration.

\subsection{The adjacent sections}
\begin{proposition}\label{six-inputs}
We have $0<j<H$. Each jump of $P$ meets level three, possibly at
an endpoint.
\begin{enumerate}
\item $Q_j$ has an integral vertex and $B_3\cap V_j=\varnothing$.
For any strict separator $g$ with $\max_{B_3}g<\min_{V_j}g$,
every minimizing vertex of $Q_j$ is fractional.
\item The two intersections
\[
           B_2\cap V_{j+1},\qquad B_4\cap V_{j-1}
\]
are nonempty but contain no lattice point.
\item Each consecutive pair of rays in the smooth subdivision of
the normal cone of a jump of $Q$ gives the incident facet slacks
at a parallel jump in $P$. For every jump of $P$ there is a lattice
point of each $X_i$, $i=2,3,4$, with both incident slacks at most one.
\item Let $f$ be a facet slack of $P$ through a jump. For $i=2,4$,
if the height is primitive on this facet and it contains two distinct
jumps, $X_i$ contains a nontrivial lattice segment of constant
$f\le1$. If all heights on its affine lattice have one parity, then
$W_i(f,3)$ holds.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemmas~\ref{degree-found} and~\ref{nearboundary}, $Q$ is
three-dimensional and the primitive facet slacks of $Z$ are at
least three. In particular $0\le j\le H$. Lemma~\ref{integer-sections}
gives disjointness and~\eqref{section-support} the assertion about
minimizers, also excluding the two endpoints since $Q_0,Q_H$ are
integral. Applying Lemma~\ref{arc} with $i=2$ in
both orientations proves part~2, since a common lattice point would
give a split. Every jump in $P$ lies between levels one and five,
so it meets level three.

Parts 3 and 4 follow from fan refinement and part~4 of
Lemma~\ref{local-sections}, reversing height if needed, except for
the assertion on $X_3$. If the jump misses the lattice at three its
ends have heights two and four. At least one of the transverse
increments is odd, hence $\pm1$. Its counterpart at the other end
has the same parity since the corresponding steps differ by an
integral multiple of the jump step. The two first points off the
jump in this facet thus bracket three. At level three their segment
gives a lattice point, since in the smooth coordinates the two slacks
are one and zero and the remaining coordinate is integral by parity.

It remains to show that $Q_j$ has an integral vertex. Suppose all
vertices $w$ of $Q_j$ are fractional. Using $2w=w^-+w^+$ and
convexity we get
\[
       2Q_j=Q_{j-1}+Q_{j+1}=V_{j-1}+V_{j+1}.
\]
Thus both adjacent sections are integral by comparison of support
functions. By part~2, $X_2$ and $Z-Q_{j+1}$ meet.

We check Lemma~\ref{wedge} for $X_2,Z-Q_{j+1}$. Each side normal
of $Q_{j+1}$, including either normal of a segment, exposes a side
of $Q_j$ by the displayed identity. The support profile is affine
on $[j-1,j+1]$ by equality in concavity. Thus the lift of the
normal using this slope exposes a facet containing the jumps at
the two ends of the side of $Q_j$. The corresponding facet of $P$
contains two distinct jumps, one from the smooth cone next to this
facet ray in each of the two jump cones. Part~4 supplies precisely
the required test at the target slack, which is an admissible
value on the lattice of level two by subtraction of $w^+$ from $Z$.
If $X_2$ is a segment, all the segments supplied by part~4 are
parallel to it, and we conclude as in Lemma~\ref{integer-sections}.
We obtain a split, a contradiction.
\end{proof}

\subsection{Comparing supports in the three planes}\label{six-support}
We use inward normals. Fix a fractional vertex $q$ of $Q_j$.
For the three planes containing $B_i$ we take the respective origins
\[
             o_2=q^+,\qquad o_3=q,\qquad o_4=q^- .
\]
Thus we align the three planes by translating along the jump
through $q$. We write $B$ for either of the two outer polytopes
$B_2,B_4$ in these coordinates. Both avoid the origin, as otherwise
$Z$ would split.

The cone of forms minimized at $q$ on $Q_j$ is identified with
the inward normal cone of the jump by lifting each horizontal
form to annihilate the jump step. In particular the supports at
$q$ give the same inequalities on the two neighbouring sections
of $Q$ with these origins. To see the lattice involved,
write the primitive step as $(d,2)$ in a lattice splitting. The lift
of an integral horizontal form $R$ has last coefficient $-R(d)/2$.
Hence the forms lifting integrally have index two, and are exactly
those taking integral values on $q$ before the change of origin.
Consecutive rays of the smooth subdivision give a basis of this
sublattice. In particular their primitive spatial generators have
horizontal determinant of absolute value two. On a facet through the jump with primitive normal
$(R,t_0)$ the step of the height lattice is the gcd of the two
coefficients of $R$, since a horizontal displacement $d'$ and height
change $s'$ must satisfy $R(d')=-t_0s'$. Thus the height is primitive
unless the primitive horizontal form must be doubled to lift
integrally, in which case all heights have one parity.

Let $f$ be the primitive slack of $P$ corresponding to a subdivision
ray, $R_f$ its horizontal linear part and $m_f$ the corresponding
slack of $Z$ on $P+Q$. By additivity, in our centred coordinates,
\begin{equation}\label{six:slack}
                         R_f(Z-p-o_i)=m_f-f(p)\qquad(p\in P_i).
\end{equation}
This holds on all three planes since the slack on $Q$ vanishes at all
three origins. For any consecutive pair the upper bounds $m_f$ are
simultaneously attained on $\widehat B_3$, where their common jump
meets level three. Consequently for every horizontal form $g$
minimized at $q$ on $Q_j$,
\begin{equation}\label{six:transfer}
        \max_{B_i}g\le\max_{\widehat B_3}g,\qquad i=2,4.
\end{equation}
Also, any nonzero form in this cone lifting integrally has maximum
at least two on each $B_i$, $i=2,3,4$. Indeed, expand it in a
smooth pair and apply part~3 of Proposition~\ref{six-inputs}, using
$m_f\ge3$.

Each internal ray has two parallel jumps on its facet by the adjacent
smooth cones. An extreme ray also has two distinct jumps there if
the other endpoint of the corresponding side is fractional, as we
saw in the proof of Proposition~\ref{six-inputs}. For either kind
of ray part~4 supplies, in the primitive case, a nontrivial lattice
segment in $B$ at constant $R_f\ge2$. In the parity case it supplies
such a segment at $R_f\ge0$ or a lattice point at $R_f=0$.
Here $B$ meets $R_f\ge0$ by the maximum bound, and the level $m_f$
is admissible by subtraction of $q^\pm$ from $Z$.

We record one last consequence. For a side $qq'$ with fractional
endpoints, $(q')^\pm-q^\pm$ are nonnegative integral multiples of
the primitive horizontal step towards $q'$. Both lifts on each plane
lie on the common facet, and the other incident support through $q$
gives the sign. Their sum is $2(q'-q)$.

\subsection{A distinguished vertex of the lattice hull}

\begin{lemma}\label{six:uniq}
Every strict separator of $B_3$ and $V_j$, oriented as in
Proposition~\ref{six-inputs}, minimizes on $V_j$ at a unique vertex
$v$, independent of the separator.
\end{lemma}
\begin{proof}
Suppose an edge is exposed. Use a primitive integral ordinate $y$ in
the minimizing direction and put a unit lattice segment of the exposed
face at $(0,0),(1,0)$. A minimizing vertex of $Q_j$ is
$q=(a/2,-D/2)$ with $D>0$ integral. Its triangle with this segment
has no lattice point below zero. For $D>2$, on $y=-1$ the interval
\[
                  [a/D,1+(a-2)/D]
\]
avoids integers, so $a\equiv1\pmod D$. This holds also for $D=2$ by
nonintegrality and trivially for $D=1$. Shear to make the abscissa
$1/2$ and use $q$ as origin. Our lattice points become $(\pm1/2,D/2)$.
Write $e=1$ for even $D$ and $e=2$ for odd $D$. Since $ey$ lifts
integrally, the maximum bound and strict lattice gap give
\[
              2/e\le\max_{B_3}y\le D/2-1 .
\]
Thus $D\ge5$. The two sides from $q$ reach the corresponding
abscissae $\pm1/2$ by half-integrality. Their slopes $-\sigma,\sigma'$
satisfy
\[
                     D-2<\sigma,\sigma'\le D,
\]
since the fibre cannot contain the lattice point one step below the corresponding
endpoint. In particular $q$ is unique and the neighbouring sections
satisfy $y\ge\max(-\sigma x,\sigma' x)$ in centred coordinates.

Every nonzero integral horizontal form in the cone at $q$ has positive
integral ordinate coefficient. Thus the coefficients of $ey$ in a
smooth pair sum to at most $e$. By part~3 of
Proposition~\ref{six-inputs} the loss in the maximum of $y$ from
$\widehat B_3$ to $B_3$ is at most one. By~\eqref{six:transfer}
and integrality,
\[
           y\le\lfloor D/2\rfloor\le D-3\qquad\text{on }B_2,B_4.
\]
Let $k=D-2$. Each of $y\pm kx$ lifts integrally by the parity of $D$
and $k$. Each lies in the interior of the cone, and must be a ray
since its ordinate coefficient is one. Thus $B_2$ contains a lattice segment of each
slope $\pm k$ within one of the maximum of the corresponding form,
by~\eqref{six:slack} and part~4.

On the other hand, part~2 of Proposition~\ref{six-inputs} gives
a point of $B_2$ in $y\ge\max(-\sigma x,\sigma' x)$. Such a point has
$|x|<1$. Hence $B_2$ meets $x=0$ by integrality of the projection
endpoints. Its fibre there lies strictly above zero. Indeed it avoids
the origin, and a negative fibre would put the upper boundary below
the wedge. Indeed this boundary is affine from zero to the next
integer on either available side. There its height is at most
$D-3$, whereas the wedge starts above $D-2$.
After reflecting $x$ if needed, a vertex at the minimum abscissa
$x_*\le0$ has $y\ge1$, as one sees by joining vertices at the two
extreme abscissae. But at every lattice point with $x\ge x_*+1$,
\[
                 y-kx\le D-3-k(x_*+1)=-1-kx_* .
\]
This is at least two below the support maximum and excludes the
required segment of slope $k$, since a lattice segment of that slope must change
abscissa by at least one. This proves uniqueness. Since the
strict separators form a convex cone, the vertex cannot change.
\end{proof}

As $Z-v$ is a lattice point, $v\notin\widehat B_3$.
We may choose a generic strict separator $g$ of $v$ from
$\widehat B_3$ with $\max_{\widehat B_3}g<g(v)$. It separates
\emph{all} of $V_j$ from $B_3$. Indeed, move linearly from a
known strict separator of $V_j$ and $B_3$ to $g$. Throughout the
motion $v$ remains strictly separated from $B_3$, so the first tie
for the minimum on $V_j$ would contradict Lemma~\ref{six:uniq}.
Let $q$ be the unique minimizer of $g$ on $Q_j$.

\begin{lemma}\label{six:normal}
In suitable lattice coordinates with origin $q$, after positive
rescaling,
\[
  v=(1,1/2),\quad g=y+r x,\quad r>0,\quad
  Q_j\subset\{x\ge0\},\quad Q_j\cap\{x=0\}=\{q\}.
\]
The central lattice coset is $\mathbb Z\times(\mathbb Z+1/2)$.
\end{lemma}
\begin{proof}
The vector $2(v-q)$ is primitive, since an odd divisor greater than
one gives a lattice point on the open segment $qv$, and even divisors
are impossible. Choose coordinates $(u,w)$ with $v=(1/2,0)$ and
shear to write $g$ up to scale as $u-\alpha w$, $0\le\alpha<1$.
If $\alpha=0$ or $1/2$, the form $2u$ or $2u-w$, respectively,
would lift integrally, take value one on $v$ and have maximum at
least two on $B_3$. Replacing $(u,w)$ by $(u-w,-w)$ if necessary gives
$0<\alpha<1/2$.

Let $(u_0,w_0)$ be a vertex of $Q_j$ with $w_0>0$. Then $u_0\ge1/2$ by
half-integrality and minimality at $q$. If $2u_0\le w_0$, its segments
to $q,v$ bracket $(1/2,1)$ on the row $w=1$, a lattice point
improving on $v$. Apply the same argument with $(u-w,-w)$ and
$1-\alpha>0$ when $w_0<0$. In either case $2u_0-w_0>0$. At $w_0=0$ only $q$ has $u_0=0$. Now take
$x=2u-w$ and $y=u$, so $r=\alpha/(1-2\alpha)$.
\end{proof}

Denote by $L<U$ the slopes of the sides from $q$. Both are finite,
and $L\le1/2\le U$. The corresponding supports imply on either
neighbouring section of $Q$, with origin $q^\pm$,
\[
       x\ge0,\qquad Lx\le y\le Ux.
\]
By part~2 of Proposition~\ref{six-inputs}, $B$ meets this wedge
away from the origin. Yet~\eqref{six:transfer} gives
\begin{equation}\label{six:g}
                 g=y+r x<h:=1/2+r\qquad\text{on } B.
\end{equation}
The horizontal forms lifting integrally through the jump are
$a_1 x+2a_2 y$ with $(a_1,a_2)\in\mathbb Z^2$. Consecutive rays in these
coefficient coordinates have determinant of absolute value one.

\subsection{Pairs of increasing lattice points}

\begin{lemma}\label{six:test}
Use lattice coordinates centred at a fractional vertex of $Q_j$
with central lattice coset $\mathbb Z\times(\mathbb Z+1/2)$.
Suppose both incident sides point into $x>0$, the upper slope is
positive, and $x$ is an internal ray of the smooth subdivision.
Then on either neighbouring plane, centred at the corresponding
lift, $B$ contains lattice points $(x_1,y_1),(x_2,y_2)$ with
$1\le x_1<x_2$ and $y_1<y_2$.
\end{lemma}
\begin{proof}
Reverse height if necessary to put the chosen plane at $i=2$.
The ray adjacent to $x$ towards the upper side is $p x-2y$ with
integral $p>0$, by the determinant and upper slope conditions.
Use the corresponding jump in $P$ with slacks $c,b$ in this order.
By~\eqref{six:slack} we have
\[
                  x=m_c-c,\qquad 2y=p x-m_b+b.
\]
The restriction of height to $c=0$ is primitive, so $\beta$ is odd
in Lemma~\ref{local-sections}. This facet has two parallel jumps
since $x$ is internal. Apply part~5 of that lemma with $e=1$ in
reverse order. Then $c\le2$ decreases strictly and $b$ does not
decrease. As $m_c\ge3$ both assertions follow.
\end{proof}

In particular the first point in such a pair satisfies $g<-1/2$
under~\eqref{six:g}, since both coordinates increase by at least
one. The ray assumption is automatic when the initial slopes have
opposite signs. Indeed every nonzero integral form in the cone then
has positive integral abscissa coefficient, forcing $x$ itself to
be a ray.

\begin{lemma}\label{six:two}
Suppose Lemma~\ref{six:test} applies in coordinates $(x,y)$ and
$(\xi,\eta)$ with the same origin on the chosen neighbouring plane.
Let $x,\xi$ be independent and $g$ a positive combination of them.
If on $B$ we have
\[
     g=a x+b y=a' \xi+b'\eta<h\le\min(a+b,a'+b')
\]
with all four coefficients positive, then $B$ cannot meet
$\{x,\xi\ge0\}$ away from the origin.
\end{lemma}
\begin{proof}
Taking the first point in each pair gives two points of $B$ with
$g<0$, one with $x>0$ and one with $\xi>0$. Scale them by positive
factors to $p,p'$ on $g=-1$. They bracket the entire part of this
line with $x,\xi\le0$, in particular the negative multiple of any
proposed meeting point $u$ (Figure~\ref{fig:two}). Thus the two original
points and $u$ would contain the origin in their convex hull,
contrary to $0\notin B$.
\end{proof}
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1.35cm,>=stealth,font=\small]
\draw[->] (-1.88,0)--(1.37,0) node[right] {$x$};
\draw[->] (0,-1.74)--(0,1.04) node[above] {$\xi$};
\draw[thin] (-1.74,.74)--(.74,-1.74) node[right] {$g=-1$};
\draw[very thick] (-1,0)--(0,-1);
\draw[thick] (-.60,-.40)--(1.08,.72);
\draw[densely dashed] (-1.5,.5)--(1.08,.72)--(.5,-1.5);
\fill (-1.5,.5) circle (1.3pt) node[above] {$p'$};
\fill (.5,-1.5) circle (1.3pt) node[right] {$p$};
\fill (1.08,.72) circle (1.3pt) node[above] {$u$};
\fill (-.60,-.40) circle (1.3pt) node[below left] {$-u/g(u)$};
\fill (0,0) circle (1.3pt) node[below right] {$0$};
\end{tikzpicture}
\caption{The segment $pp'$ contains $-u/g(u)$. The heavy segment is
the part of the line $g=-1$ in the negative quadrant.}
\label{fig:two}
\end{figure}

At our original vertex $q$ the form $x$ is a ray when $L<0$ by
the opposite signs of the slopes. If $L\ge0$ then both $x$ and
$2y$ are rays, the latter a boundary ray for $L=0$.
Indeed each takes value one on $v$, and every integral lift in the
cone takes a nonnegative integral value there. If either is missing,
its smooth expansion must be $cF+G$ with $c\ge1$, a boundary ray
$F=\pm(x-2y)$ vanishing at $v$ and a ray $G$ taking value one.
Both $x$ and $2y$ then belong to the cone of $F,G$ since they
differ by $\pm F$. Their maxima on $\widehat B_3$ are therefore
simultaneous and at least three, contradicting $g<g(v)$ there.

\subsection{Nonnegative lower slope}

Assume $L\ge0$. If $L>0$ put $q'=q$ and $T_3=T_2=T_4=0$.
Otherwise let $q'=(T_3,0)$ be the other endpoint of the horizontal
lower side. It is fractional since the line contains no lattice
point of the middle plane. Write $(T_i,0)$ for its lifts on the
neighbouring planes. In either case
\[
                 T_i\in\mathbb Z_{\ge0}\ \ (i=2,4),\qquad T_2+T_4=2T_3.
\]
We claim for each $i=2,4$ that
\begin{equation}\label{six:strip}
            rT_i<1/2,\qquad rT_i<g<h\quad\text{on }B\cap\{y\ge0\}.
\end{equation}

Indeed $B$ has no lattice point on $[0,T_i]\times\{0\}$, since this
segment belongs to the corresponding section of $Q$. On the other
hand $B$ meets the wedge in $x>0,y\ge0$. Join this point to the first
point of the pair in Lemma~\ref{six:test}, where $x>0$ and $g<-1/2$.
Thus $B$ meets $y=0$ at positive abscissa, and its whole intersection
with this line lies in $x>0$, since it avoids the origin.

For $T_i>0$ we show that this intersection contains a lattice point.
Otherwise it lies in an open unit interval $(l,l+1)$ with $l\ge0$
integral. Apply the parity alternative of Section~\ref{six-support}
to the ray $2y$. There is a horizontal lattice unit segment in $B$
at positive ordinate, with endpoints $(-a,d),(1-a,d)$ for integers
$a,d\ge1$ by~\eqref{six:g}. The two points of Lemma~\ref{six:test}
have $y<0$, also by~\eqref{six:g} and absence of a lattice point
at zero. Joining both upper endpoints to either lower point $(x,-b)$
gives
\[
                    d(x-l-1)<(a+l)b<d(x-l).
\]
Thus $b$ increases strictly with $x$, a contradiction.

When $T_i>0$ the lattice point thus obtained has $x\ge T_i+1$,
giving $rT_i<1/2$. The entire crossing has $x>T_i$ since $(T_i,0)$
is excluded. Both inequalities hold also for $T_i=0$. Join any point of $B$
with $y>0$ to the first point of the increasing pair. At their
crossing with $y=0$ we have $g>rT_i$, proving~\eqref{six:strip}.

At $q'$ use the smooth ray $2y$ and its neighbour with negative
abscissa coefficient. The latter is $-x+A y$ with integral $A$
by the determinant condition. Evaluating it on $v-q'$ gives
$A\ge2-2T_3$. For the corresponding slacks $c,b$ in this order,
$\beta$ is even by the parity restriction on $c=0$. Part~5 of
Lemma~\ref{local-sections} with $e=2$ gives two points on plane
$i=2$, where in the original coordinates we have
\[
                 2y=m_c-c,\qquad x=T_2+A y-m_b+b .
\]
Both ordinates are nonnegative since $c\le3$. As $c$ increases by
a positive even amount it increases by two. Thus $y$ drops by one
while $b$ increases by at most one. The decrease of $g$ is at least
\[
          1+r(A-1)\ge 1+r(1-2T_3)>1/2+r(1-T_2)=h-rT_2 ,
\]
using $rT_4<1/2$. This contradicts~\eqref{six:strip}.

\subsection{Negative lower slope}

Assume $L<0$. We seek a second choice of coordinates to which
Lemma~\ref{six:two} applies. The lower side from $q$ meets
$y=-1/2$ by half-integrality. Write
\[
       \tau=-1/(2L),\qquad N=\lceil\tau\rceil-1
\]
for the abscissa of this crossing and the largest integer strictly
below it, respectively.

We first claim $Nr<1$. Otherwise $N>0$ and the lattice involution
$\xi=x+2Ny,\ \eta=-y$ preserves the central lattice coset. Since
$1+2NL>0$, both sides point into $\xi>0$ with slopes of opposite
signs. Moreover
\[
 g=r\xi+(2Nr-1)\eta=\left(r-\frac1{2N}\right)x+\frac1{2N}\xi,
 \qquad h<r+2Nr-1.
\]
The nonzero meeting of $B$ with the wedge therefore contradicts
Lemma~\ref{six:two}.

Thus the lattice point $W=(N+1,-1/2)$ is absent from $Q_j$,
since $g(W)<g(v)$.
The crossing $(\tau,-1/2)$ shows that the entire section at
$y=-1/2$ lies strictly left of $W$. For every vertex $(D/2,-K/2)$
below zero, with $D,K$ positive integers, use the lower support and
the join to $v$ to obtain
\[
     D/(2K)\ge\tau>N,\qquad 1+\frac{D-2}{K+1}<N+1.
\]
Hence $2NK+1\le D\le N(K+1)+1$, forcing
\[
                     D=2NK+1,\qquad N(K-1)=0.
\]

In particular the first lower endpoint $q'=(D/2,-K/2)$ is fractional
and $qq'$ is half a primitive step. The form $\xi=y+(1-K)x$ is
uniquely minimized at $q'$. Indeed for $N>0$ the only negative vertex
is $(N+1/2,-1/2)$ and $\xi=y$. For $N=0$ we have $D=1$. The next
vertex on the lower boundary has $x\ge1$. Indeed the supporting
line $x=0$ meets the polygon only at $q$, and a vertical side at
$x=1/2$ would separate $q$ from $v$. Now use half-integrality.
The side from $q'$ to this next vertex has slope greater than $K-1$,
since otherwise the fibre at $x=1$ contains $W$. This proves the
assertion in this case too.

The two lifted displacements along $qq'$ sum to one primitive step.
Thus on one of the neighbouring planes the lifts coincide.
Use $(\xi,\eta)=(y+(1-K)x,x)$ on differences from $q'$ or its
lift. The central coset is unchanged since $D$ is odd and
$\xi(q')=(1-2K)/2$ before recentring.
In this system both sides point into $\xi>0$ and the slope towards
$q$ is negative. The nonzero meeting in part~2 of
Proposition~\ref{six-inputs} has $x,\xi>0$ by the two inherited
wedges. Thus the upper slope is positive since $\eta=x$ on this
plane. Finally
\[
           g=\xi+(r+K-1)\eta=\xi+(r+K-1)x,\qquad h<r+K.
\]
Lemma~\ref{six:two} excludes this meeting as well. This completes
the proof at width six.\hfill$\square$

\section{Eight lattice points}\label{geometry}
For the rest of the proof we assume that $Z$ is a missing sum.
By Sections~\ref{small-widths}--\ref{six:sec:sixproof} we have $n\ge7$.
If an integral form has width seven on $P$, both of its extremal faces are
facets. Recall that $Y=Z-P$ and that $Q$ is three-dimensional. Put
\[
                        \mu=3/7,\qquad \rho=4/7.
\]
We use the triangulation of $\partial Q$ from Lemma~\ref{mesh}.
Its sides and all primitive edge steps of $Y$ belong to $\mu(Y-Y)$,
and each triangle fits by translation in $\rho Y$.
The identity $\mu+\rho=1$ will be useful immediately.

\subsection{How many facets are needed?}\label{sec:contacts}
Consider a subsystem of the facet inequalities of $Y$ and $Q$
which has no lattice solution and is minimal under inclusion.
At most eight inequalities occur by Lemma~\ref{enlargement}.
We call those from $Y$ the \emph{first inequalities}, and those from
$Q$ the \emph{partner inequalities}. We will obtain the reverse bound eight
by two quite different arguments.

\begin{lemma}[Sweeping the boundary]\label{lem:sweep}
For each nonzero lattice vector $v\in(1-\rho)(Y-Y)$ some
boundary mesh vertex $q$ of $Q$ satisfies $q+kv\in Y$ for a
positive integer $k$.
\end{lemma}
\begin{proof}
Suppose the assertion is false. Label the successive layers of vertices $q+kv$,
$k=0,1,\ldots$, by strict separators above $Y$. At a sufficiently
distant layer take one constant label positive on $v$. Each
mesh triangle plus $[0,v]$ fits in a translate of $Y$, by adding
the two fits into $\rho Y$ and $(1-\rho)Y$. Thus the six labels
at consecutive layers are positive on a common vector. Straight
interpolation followed by normalization gives a homotopy from
the map of degree one in Lemma~\ref{degree-found} to a constant.
\end{proof}

Consequently at least three partner inequalities are needed. Indeed,
otherwise take for $v$ a side of the triangulation in the first
retained facet of $Q$, oriented so as not to increase the left side
of the second inequality, written with $\le$. With just one inequality
either orientation works, and with none we take any side.
The point $q+kv$ in Lemma~\ref{lem:sweep} then satisfies every
retained inequality.

The corresponding result for $Y$ is the following. Weak separation
in its statement is useful.

\begin{proposition}\label{prop:four}
There cannot be four nonzero real linear forms
such that every $q\in Q\cap M$ satisfies $g(q)\ge h_Y(g)$
for at least one of the four forms $g$.
\end{proposition}

We give the proof in Appendix~\ref{sec:four}. Here is the geometric
reason for singling out four. Degree forces the normals to span
positively, so four supporting planes enclose a tetrahedron. Every
triple of labels occurs on a triangle. This gives four estimates on
the support of $Q$, from which we construct a common region large
enough to force a lattice point on the inner side of all four planes.

In particular we need at least five first inequalities, since every
site of $Q$ violates one of them. Thus we have exactly five first
and three partner inequalities. Apply Lemma~\ref{enlargement} to
these eight, using primitive outer normals. Denote the intersection
of the eight \emph{closed} enlarged half-spaces by $C$ and that
of the first five by $K$. Write $a_i$ for the lattice point on
the $i$-th plane, called its \emph{contact}. Thus
\[
 Y\subset\operatorname{int}K,\qquad
 M\cap\operatorname{int}C=\varnothing,\qquad
 a_i\ \text{is strict on every row except }i.
\]
Every site of $Q$ is strict on all three partner inequalities,
so weakly violates a first one. This gives a strict separator
from $Y$, as the bound was increased by at least one.
The first five normals therefore span positively by degree,
and $K$ is bounded. Notice that the contacts are vertices of
their own convex hull. Each one is uniquely exposed there by the
normal of its plane.

\subsection{Midpoints and parity}
There is a useful way of attaching one of the eight contacts
to \emph{every} lattice point.

\begin{lemma}\label{terminal}
We have $C\cap M=\{a_1,\ldots,a_8\}$. Starting from any lattice
point $x$, replace $x$ by $(x+a_i)/2$, where $a_i\equiv x\bmod 2M$.
This procedure reaches a contact after finitely many steps.
If it ends at $a_j$, the initial point weakly violates row $j$.
\end{lemma}
\begin{proof}
Suppose first $x\in C$. The midpoint lies in $C$ and is strict
on the other seven rows. Hence it must lie on row $i$ and have
the parity of $a_i$, since the midpoint with any other contact
is interior. Iterating shows that $x-a_i$ is divisible by every
power of two. Thus $x=a_i$.

For arbitrary $x$, the distance to the convex hull of the contacts
decreases by at least a factor two at each step. This hull is compact
and its only lattice points are the contacts, so the procedure
terminates. A strictly satisfied inequality stays strict.
\end{proof}

We refer to the last contact as the terminal contact of $x$.
If an integral affine height $z$ takes just the values zero and
one on the contacts, it takes each value four times, by parity.
The midpoint operation changes the height by
$z\mapsto\lceil z/2\rceil$. In particular the terminal contact is
at height one precisely when the original height was positive.

\subsection{Excluding two consecutive contact levels}\label{binary}

\begin{proposition}\label{prop:binary}
An integral linear form of width at most ten on $Y$, if nonzero, has
width at least two on the eight contacts.
\end{proposition}
\begin{proof}
Pass to a primitive form. By parity the only alternative is an affine
integral height $z$ with four contacts at each of zero and one.
Orient it so that at most one partner contact is above, at one.

Label each mesh vertex by the primitive outward normal of the row of
its terminal contact. This is a first inequality and strictly
separates the vertex from $Y$. Apply~\eqref{directional} to the
linear part of $-z$, with $d=1-\rho=3/7$.
The three labels are distinct and at most two first contacts are
below. Thus some vertex $q$ of this triangle terminates above and
has $z(q)\ge1$. Consequently
$H=\max_Y z>1+dw$, where $w=w_z(Y)$. A top vertex of $Y$
therefore terminates at a partner contact at height one. Denote this unique contact by $a_j$.

Put $r=z+w-H$ and let $m$ be the greatest integer strictly below
$4w/7$. Thus $m=3,4,5,5$ for $w=7,8,9,10$, respectively. Every site
of $Y$ with $r\ge m$ has $z\ge1$ and terminates at $a_j$.
For the primitive outward normal $f$ of its row let
$s=f-\min_Y f$ and $W=w_f(Y)$. By compatibility $s=0$ is a facet
of $Y$. Applying~\eqref{directional} to $f$ gives
$h_Q(f)>\min_Y f+3W/7$. For the indicated sites $f(v)\ge f(a_j)>h_Q(f)$,
so integrality gives
\begin{equation}\label{eq:cap}
 v\in Y\cap M,\qquad r(v)\ge m
 \quad\Longrightarrow\quad s(v)\ge 2+\lfloor 3W/7\rfloor.
\end{equation}

Choose a vertex maximizing $r$ on $s=0$, with value $R<m$.
If $R=0$, then $f$ is the linear part of $z$, contradicting
$f(a_j)>h_Q(f)$ at a mesh site of height at least one. Thus $R\ge1$.
Only the transverse step can increase $r$, and it must, say by $h$.
It reaches $s=1$, so $R+h<m$. In smooth vertex coordinates
\[
 x,y,s\ge0,\quad r=R-a x-b y+h s,\qquad
 1\le a\le R,\quad 0\le b\le a,\quad 1\le h\le m-1-R.
\]
Indeed the two losses cannot both vanish at an intermediate height,
and the first steps bound them by $R$.

Starting here, follow a primitive step of largest increase in $r$
to the end of its edge. Repeat until height $w$, using the tie rule
of Appendix~\ref{app:walk}. The walk has length at most $w-R$. Its possible
directions are bounded since consecutive tangent bases differ by
two integral shears and every step changes $r$ by at most
$\lfloor3w/7\rfloor$. The essential observation is that we can
apply \eqref{eq:cap} also to integral midpoints of the sites seen
along the walk. These few extra sites exclude every walk.
The verification is given in Appendix~\ref{app:walk}.
\end{proof}

\subsection{Two area estimates}\label{sec:shadows}
We shall change the Euclidean metric several times. In doing so we
need to retain two pieces of lattice information. The first is a
lower bound on areas in a lattice quotient of rank two. The second
bounds the determinant on the lattice \emph{parallel} to a facet.
These estimates apply to any smooth $Y$ as at the beginning of
this section.

A pair $f,g\in M^*$ is called \emph{saturated} if $(f,g)$ maps
$M$ onto $\mathbb Z^2$. Measure areas in these quotient coordinates,
with the unit square of area one. A \emph{doubled area} is twice
the usual area.

\begin{lemma}\label{lem:shadows}
Let $f,g$ be a saturated pair. Every convex polygon containing $(f,g)(Y)$
has doubled area at least $60$ if it has at most six sides,
and at least $63$ if it has at most four sides.
\end{lemma}

\begin{lemma}\label{lem:facetdet}
For any facet $F$ of $Y$ and real linear forms $u,v$,
\[
       \left|\det\big(u|_{M_F},v|_{M_F}\big)\right|
               \le\frac{w_u(Y)w_v(Y)}8,\qquad
       M_F=M\cap\operatorname{span}(F-F).
\]
Here the determinant is taken in any lattice basis of $M_F$.
\end{lemma}

The first estimate is proved by considering the possible small images
and rotating the sides of a least area enclosing polygon. For the second,
a chord of $Y$ parallel to $F$ bounds the restriction of every form
of width one. It suffices to find enough such chords near one vertex
of $F$. Both proofs are given in Appendix~\ref{app:area}.

Here are the two changes of units we shall use. In Euclidean
coordinates let the lattice have covolume $\delta$, i.e.\ volume
$\delta$ for a fundamental parallelepiped. It may have been translated,
in which case we use the lattice of differences. We identify forms
with vectors.
\begin{enumerate}
\item Orthogonal projection onto the span of $f,g$ multiplies areas
in quotient coordinates by $1/|f\times g|$, by the Jacobian of
$(f,g)$ on that plane.
\item If $f$ is a primitive facet normal then the parallel lattice has
covolume $\delta|f|$ in that plane. In particular
\begin{equation}\label{eq:restriction}
 \delta|\det(f,u,v)|\le w_u(Y)w_v(Y)/8.
\end{equation}
Indeed, adjoin to a basis of the parallel lattice a vector on which
$f$ is one, and apply Lemma~\ref{lem:facetdet}.
\end{enumerate}

\subsection{Covering by ellipsoids}\label{frame}
An ellipsoid becomes a ball after a linear change of coordinates.
To decide whether every translate contains a lattice point we will use
the following consequence of Selling reduction \cite{Selling,CS}.
We identify vectors with linear forms by the inner product.

\begin{lemma}\label{lem:frame}
Let $\Lambda$ be a Euclidean lattice of dimension two or three and let
$\ell_1\le\cdots\le\ell_d$ be the successive minima of its dual
for the unit ball. Thus $\ell_i$ is the least radius giving
$i$ linearly independent dual vectors. We do not require them
to extend to a lattice basis. The covering radius $R$ of $\Lambda$,
the supremum of distances to $\Lambda$, satisfies
\[
                        4R^2\le\sum_i\ell_i^{-2}.
\]
\end{lemma}
\begin{proof}
We first choose lattice vectors $b_0,\dots,b_d$ with sum zero, any $d$ a
basis, and with pairwise nonpositive scalar products. To see existence
in dimension three, start with any basis and the negative of its sum.
For $b_i\cdot b_j>0$, negate $b_i$, keep $b_j$ and add the old $b_i$
to the other two. This preserves the conditions on sums and bases and
reduces the sum of squared lengths by $2b_i\cdot b_j$. Discreteness
gives termination. In the plane take a basis minimizing the sum of
squared lengths and choose the signs to give a nonpositive dot product.
Adding one vector to the other cannot shorten it, so the negative sum
completes the required triple.

For $v=\sum a_i b_i$ put $f_{ij}(v)=a_i-a_j$, a well-defined nonzero
dual lattice form. For $i<j$ put $p_{ij}=-b_i\cdot b_j$. The Gram
matrix has row sums zero, whence
\[
 |v|^2=\sum_{i<j}p_{ij} f_{ij}(v)^2,\qquad
 I=\sum_{i<j}p_{ij}f_{ij} f_{ij}^{\mathsf T}.
\]
To round any point $v$, fix $a_0=0$ and use a common uniform
threshold in $[0,1]$, rounding each $a_i$ upwards just when its
fractional part exceeds the threshold, and downwards otherwise.
Each difference is rounded without bias to its floor or ceiling.
Hence the expected squared error is
\[
  \sum_{i<j}p_{ij}\{f_{ij}(v)\}(1-\{f_{ij}(v)\})
  \ \le\ \tfrac14\sum_{i<j}p_{ij}.
\]
Here $\{x\}$ denotes the fractional part of $x$. The weights $p_{ij}|f_{ij}|^2$ have total $d$ and those on any
subspace sum to at most its dimension, by taking the trace after
projection in the identity above. Thus their cumulative weight up
to length $t$ is at most $\#\{i:\ell_i\le t\}$. Integrating against
$2t^{-3}\,dt$ proves $\sum p_{ij}\le\sum\ell_i^{-2}$.
\end{proof}

\section{An ellipsoid between eight planes}\label{sec:support}
The five first planes bound $K$. A three-polytope with five facets has
at most six vertices. We know very little about the positions of
the other three planes. Each leaves $Q$ at least one lattice unit
on its inner side. By compatibility its outward normal attains
its minimum on $Y$ along a facet.

Our aim is to put a large ellipsoid in $C$. Its size has to be understood
relative to $Y$. For instance, if we take the ellipsoid as unit ball,
a bound on the diameter of $Y$ gives a lower bound on the length of
every nonzero dual vector. For two independent vectors the analogous
quantity is the area of a projection. The following proposition gives
the precise bounds we need. Throughout the section $\delta$ denotes the
covolume after the indicated change of coordinates, including its dilation.
We transport the lattice and its dual together, so primitivity and
lattice heights are preserved.

\begin{proposition}\label{prop:enclosure}
For the eight inequalities constructed in Section~\ref{sec:contacts},
there are coordinates of lattice covolume $\delta$ with one of
the following properties.

\begin{enumerate}
\item $Y$ lies in a polytope with at most six vertices, squared diameter
at most $151.39$, and squared doubled area of every orthogonal projection
onto a plane at most $29000$. Here $\delta<7$ and $C$ contains
a closed ball of radius $1+\delta/10$.

\item $Y$ lies in a translate of the tetrahedron with vertices
$(\pm1,\pm1,\pm1)/2$ of positive sign product. Here $\delta<1/100$,
and $C$ contains a closed ellipsoid with coordinate semiaxes $i,j,j$
in some order, $0<i\le j$. For one of the $13$ rows
$(l_*,x_*,K_*,L_*,H_*)$ of \texttt{supportcode/axes.csv},
\[
 l_*\le 10^6\delta\le x_*,\qquad 100ij=K_*,\qquad L_*\le j\le H_*.
\]
\end{enumerate}
\end{proposition}

The two alternatives have a simple interpretation. If the five
planes are well placed, we shall find a ball directly. If one of
them is almost redundant, we use a tetrahedron containing $Y$.
In this case two of the partner planes may be nearly parallel and
close to one another. We allow a shorter axis in one direction.

\subsection{Projection areas and covolume}\label{projections}
Let $n_i$ be the outward face vectors of a three-polytope, of lengths
equal to the doubled facet areas. Its doubled area in orthogonal
projection along a unit vector $u$ equals $\sum_i|n_i\cdot u|/2$,
since the two visible sides project onto the same polygon. Thus the
largest doubled area is $\max_{\epsilon_i=\pm1}|\sum_i\epsilon_i n_i|/2$.
In particular, for the tetrahedron with vertices
$(\pm1/i,\pm1/j,\pm1/j)/2$ of positive sign product, $0<i\le j$,
it is at most $2/(ij)$. Indeed the four face vectors are
$(\pm i/j,\pm1,\pm1)/(ij)$ of negative sign product.
Their sum is zero, a single one has length at most $\sqrt3/(ij)$,
and the sum of any two has length at most $2/(ij)$.

The following elementary estimate gives both covolume bounds, once we have the enclosing polytopes.
If a shortest lattice vector has length $a$, disjoint balls of radius
$a/2$ give $a^3\le6\delta/\pi<2\delta$. The orthogonal projection
along this primitive vector has lattice covolume $\delta/a$.
Hence if doubled projection area of the enclosure is bounded by $S$
in the metric and bounded below by $m_0$ in lattice units, then
\[
            m_0\delta/a\le S,\qquad \delta^2<2(S/m_0)^3 .
\]
Use Lemma~\ref{lem:shadows} with
$(S,m_0)=(\sqrt{29000},60)$ or $(2,63)$.

\subsection{Five slacks and expansion of the mesh}

Write the five inequalities of $K$ with primitive integral outer normals.
A nonnegative relation among the normals expresses a constant as a
nonnegative combination of the five inward slacks. The nonnegative relations on the five normals of $K$ form a pointed
two-dimensional cone containing a strictly positive relation, by positive
spanning. Normalize each extreme relation so its linear combination of
these slacks is the constant one. Multiply each slack by the
larger of its two coefficients, calling the result $z_i$ and the
multiplier $c_i$. In the resulting relations each column has maximum
one. Each relation has a zero entry, and each strictly exceeds the other
in at least two entries. Indeed a unique positive entry in their
difference is impossible by evaluating at the corresponding contact,
where only its own slack vanishes. Thus, after interchanging the
relations if necessary, the first is strictly larger in just two
columns. The second is strictly larger in at least two of the
remaining columns. Put a zero of each relation at an end and order
the middle columns to obtain
\[
 a=(1,1,r,v,0),\qquad b=(0,\ell,1,1,1),\qquad
 0\le v\le r\le1,\quad 0\le\ell\le1,\qquad a\cdot z=b\cdot z=1.
\]
Rank three identifies our space with this affine three-space. Thus in
$X=(z_2,z_3,z_4)$ we have
$z_1=1-z_2-rz_3-vz_4,\ z_5=1-\ell z_2-z_3-z_4$ and $K=\{z\ge0\}$.
All five slacks have width at most one on $K$.

Let $\sigma$ be least such that $Y$ fits by translation in $\sigma K$,
and put $\tau=1/\sigma-1$. Compactness, full dimension and strict
inclusion give $0<\sigma<1$. Every lattice mesh vertex of $Q$ strictly
satisfies the three enlarged partner inequalities and hence weakly violates a
first inequality. Such a label strictly separates it from $Y$.
For any $c\in\operatorname{int}K$ expand $Q$ about $c$ by $1/\sigma$,
obtaining $\widehat Q$. Old violations become strict. Mesh sides now lie
in $\mu(K-K)$ and each triangle fits in a translate $t+\rho K$.
Relabel by any strictly violated first row. The degree is unchanged,
since for any interior $b_0$ of $K$, each old or new outward label $g$
on this triangle satisfies
$g(t-(1-\rho)b_0)>0$, by evaluation at its vertex.
Thus the straight homotopy of the interpolated labels avoids zero.

There are two changes of scale here. We expand $Q$ to estimate its
support from the triangles. For the covering argument we keep the
original polytopes and instead use the following coordinates. Let $B$
be an invertible matrix and $x_0$ an interior point of $K$, both
in the free coordinates $X$. For any set, a subscript $y$ denotes
its image in the new coordinates. In coordinates $y=B^{-1}(X-x_0)/\sigma$, put
$\mathcal L=B^{-1}(K-x_0)$ and denote the covolume by $\delta$.
Then $Y_y$ fits in a translate of $\mathcal L$ and $K_y=(1+\tau)\mathcal L$.
If $h_{B^{-1}(\widehat Q-x_0)}(f)\ge \Psi(f)$ for every expansion centre,
undoing the expansion and taking the supremum over $c$ gives
\begin{equation}\label{eq:meshgain}
 h_{Q_y}(f)\ge \Psi(f)+\tau h_{\mathcal L}(f).
\end{equation}
Indeed the expansion writes the transformed point of $\widehat Q$
as the point of $Q_y$ minus $\tau B^{-1}(c-x_0)$. We may take the
supremum because the bound $\Psi(f)$ will be independent of $c$.
The two terms on the right of \eqref{eq:meshgain} serve different
purposes. The first is obtained from the triangles and the second
from the integral distances between parallel lattice planes.

\subsection{The support of the expanded polytope}
We first explain the estimate that is common to all the choices of
$B,x_0$. An outward normal is a negative multiple of the gradient of
its slack. To bound support from below, we look for a point where
a prescribed nonnegative combination of slacks is small.

Choose at each vertex a negative slack, giving priority to $2,3,4$,
then $5$, then $1$. For a generic direction, degree gives a triangle
with three distinct labels $T$ and nonnegative numbers $p_i$ supported
on $T$ such that the direction in $X$-coordinates is
$-\nabla(p\cdot z)$, writing gradients as rows. Thus, with
$f=-\nabla(p\cdot z)B$,
\[
  h_{B^{-1}(\widehat Q-x_0)}(f)
  \ \ge\ p\cdot z(x_0)-\min_{\text{triangle}}p\cdot z .
\]
Here genericity is used only to avoid the spans of pairs of labels.
We need an upper bound $\mu F$
for the minimum of $p\cdot z$ on this triangle.

At the vertex labelled $i$ the two other active slacks, with positive
parts divided by $\mu$, give a vector $u$ supported on $T\setminus\{i\}$.
Thus $u_i=0$ and $u_j=0$ for $j\notin T$.
We have
\[
 0\le u_j\le1,\qquad a\cdot u,\ b\cdot u\le4/3.
\]
The side bound proves the first inequality. Each positive part is at
most the increment from the minimum of that slack on the triangle.
After fitting the triangle in $\rho K$, these increments are bounded by
the nonnegative slacks of the fitted points with constants scaled by $\rho$,
with relation sums $\rho$. This proves the other bounds. Thus $F$ can
be taken to be the minimum over $i$ of the maximum of $p\cdot u$ on the
indicated polygon, before any further improvements.
There are two useful refinements. At the two labels $1,5$ we can
exploit the priority rule, since $X\ge0$. Also, two slacks whose
difference varies little need not be estimated separately.

Here is the second observation in detail. For $T=\{i,j,h\}$ write
$z_j-z_i=c z_h+w$ with $c\ge0$ and $w$ of width at most $W$ on $K$.
We may decrease $F$ to
\begin{equation}\label{eq:paircost}
 \max(p_h,c p_i)+W(p_i+p_j)/4
\end{equation}
if this is smaller. Indeed take the weighted mean of the values at vertices
$i,j$ with weights $p_i,p_j$ and divide by $\mu$. Writing $S=p_i+p_j$
and $t$ for the value of $z_h$ at vertex $i$ minus its value at
vertex $j$, divided by $\mu$,
the first two terms contribute at most $p_ip_j(ct+W)/S$ since both
own slacks are negative. The third contributes at most
$p_h(1-(p_j/S)\max(0,t))$. Now $|t|\le1$ and $4p_ip_j\le S^2$.
If $S=0$ use vertex $h$.

We give the precise choices and the first refinement in
Appendix~\ref{app:support}. The only parameters so far are
$\ell,r,v$ in the unit cube with $v\le r$. We cover this domain by
closed dyadic cubes and make one choice of $x_0,B$ on each cube.
Subscripts $-,+$ denote lower and upper corners. The following
are the results of the verification. Write $\mathbb B$ for the
Euclidean unit ball and $U$ for the unit ball of the $\ell_1$ norm.
\begin{enumerate}
\item In $4353$ cubes $B$ is upper triangular and $\Psi(f)=|f|$.
\item In $31\,679$ cubes put
\[
 m=(1-t+t\ell_-,t+(1-t)r_-,t+(1-t)v_-),\quad
 B_{ij}=(2\mathbf1_{i=j}-1)/(2m_i)
\]
for a recorded $t\in[0,1]$. The $m_i$ are positive. Taking weights $1-t,t$ on the two upper
inequalities and lowering their coefficients gives $m\cdot X\le1$ on $K$, so $\mathcal L$ fits in the stated
tetrahedron by applying $B^{-1}$ to the simplex $X\ge0$, $m\cdot X\le1$.
Indeed $B^{-1}=(I-\mathbf1\mathbf1^{\mathsf T})\operatorname{diag}(m)$,
where $\mathbf1=(1,1,1)^{\mathsf T}$. The images of the vertices are
zero and the three permutations of $(0,-1,-1)$.
For the octahedron $U$ we check $RU\subset10\mathcal L$.
Writing $A\ge A'$ for the two largest absolute entries of $f$, take
\[
  10\Psi(f)=dA+eA',\qquad
  (d,e,R)=(.70,1.76,3.11)\quad\text{or}\quad(.69,1.78,3.60).
\]
\end{enumerate}

\subsection{The integral gains}

Put $\alpha=8|\det B|$ and $\theta=\sigma\alpha\delta$.
Every first slack has minimum $m'_i\ge c_i\ge\theta$ on $Y$.
Indeed take three slacks of absolute Jacobian one including $z_i$,
using the three free slacks and replacing $z_2$ by $z_1$ or $z_4$
by $z_5$ when needed. On the corresponding facet of $Y$, restrict
the other two coordinates to the parallel lattice. Their determinant
has modulus $\sigma^3|\det B|\delta/c_i$ by adjoining a step of
primitive height one. As both widths are at most $\sigma$,
Lemma~\ref{lem:facetdet} gives the upper bound $\sigma^2/8$.

Subtract $\theta$ from all three free coordinates. They remain
nonnegative, and the two upper left sides decrease by
$(1+r+v)\theta$ and $(2+\ell)\theta$, respectively.
By minimality of $\sigma$ we get
\begin{equation}\label{eq:slackgain}
 1-\sigma\ge\min(m'_1+(1+r+v)\theta,m'_5+(2+\ell)\theta),
 \qquad \tau\ge\alpha\delta\min(2+r+v,3+\ell).
\end{equation}

\subsubsection*{Euclidean boxes.}
Enclose $Y_y$ by a translate of $B^{-1}K_-$, where $K_-$ uses the
lower parameters. Write $D_2,O$ for the squared diameter and squared
maximum doubled projection area of this enclosure.
Compute these from the vertices of $K_-$ listed
in Appendix~\ref{app:support} and the projection formula of
Section~\ref{projections}.
For each primitive partner form $f$, its minimizing face on $Y_y$
is a facet by compatibility. Apply \eqref{eq:restriction} with two orthonormal coordinates in
that facet. Their widths are at most $\sqrt{D_2}$, so
$\delta|f|\le D_2/8$.
Thus the partner gaps permit adding a ball of radius $\gamma\delta$
to $Q_y$ while respecting all three inequalities, where
$\gamma=\min(.07,8/D_2)$.

The lower corner contains every $K$ on the box, and the upper corner
defines a polytope contained in every $K$ there. Hence the program
\texttt{geometry.py} checks the bounds on $D_2,O$ at the lower corner and
the inclusion $1.5\mathbb B\subset\mathcal L$ at the upper corner.
The projection estimate gives $\delta<7$, so $\gamma\delta<.5$. For a second ball $w+M_0\mathbb B\subset\mathcal L$,
let $u$ collect upper bounds on the row norms of $B$ and take
$M_0^{-1}=\max_{\xi}(\xi u+|\xi B|)$ for $\xi=(1,r_+,v_+),(\ell_+,1,1)$, with
norms rounded up. Indeed the centre $M_0u$ in free coordinates works
by the five inequalities. It follows that the ball of radius $1+\gamma\delta$ about
zero fits in $\mathcal L$. Adding $\tau(w+M_0\mathbb B)$
preserves the first five inequalities, since $K_y=(1+\tau)\mathcal L$.
By \eqref{eq:meshgain} and the partner gaps the resulting ball
also satisfies all three partner inequalities. Consequently at
$\tau w$ we have a ball of
radius $1+\gamma\delta+\tau M_0$ in $C_y$. Thus we may take $R=1+G\delta$, where by \eqref{eq:slackgain}
\[
 G=\min\{.1,\gamma+M_0\alpha\min(2+r_-+v_-,3+\ell_-)\}.
\]
The minus signs denote the lower corner. The checker verifies
$G=.1$ on every Euclidean box.
All upper bounds for
square roots are computed by flooring to ten decimal places and
adding one unit of the last place.

\subsubsection*{Tetrahedral boxes.}
Here $\delta<1/100$ by the projection estimate. For a primitive partner
normal $f$ the minimizing face is again a facet.
The coordinate widths are at most one. By \eqref{eq:restriction} $\delta\|f\|_\infty\le1/8$.
Consequently $Q_y+8\delta U$ satisfies the partner inequalities.

There is a translate $w+M_0 U\subset\mathcal L$ with
$\tau M_0\ge q\delta$, where $q=4,5$ in order of the two triples.
Use
\[
 1/M_0=\max_{\xi,i<j}(\xi_i/m_i+\xi_j/m_j)
\]
for the same two rows $\xi$ as above. Indeed use centre entries
$M_0/(2m_i)$ in the free coordinates. By the formula for $B$,
at each vertex of the resulting octahedron each entry is either
zero or $M_0/m_i$ and at most two are nonzero.
Since $\xi_i,m_i\le1$ and $\alpha=4/(m_1m_2m_3)$, we get
$\alpha M_0\ge2$. The assertion follows by \eqref{eq:slackgain},
as $r_-+v_-\ge1/2$ in all boxes of the second triple, checked
directly on the records.

Shift the origin to $\tau w$ and multiply coordinates by ten.
Since $RU\subset10\mathcal L$, the first five inequalities
allow an octahedron of radius
$R+10q\delta$. By \eqref{eq:meshgain} the support function of the transformed
$Q_y+8\delta U$ is bounded below by
$(d+10(q+8)\delta)A+eA'$.
Use these increased $R,d$ at the lower endpoint $l/10^6$ of
each interval in \texttt{axes.csv}, where $l=l_*$. These bounds
hold throughout the interval.

\subsection{Placing an ellipsoid against three half-spaces}

Denote this last support function by $h$ and the increased constants
by $R,d$. We only have to fit the ellipsoid in $RU$ and check its
support against $h$ in the three partner directions. The following
argument uses the fact that there are just three such directions. Normalize each of the three forms
so $A=1$ and assign it to a signed axis attaining the maximum.
With $v'=A'$ its level
$t(f)=\min(1,(h(f)-d)/e)$ satisfies $v'\le t(f)\le1$.

If no axis receives both signs, orient the assignments positively.
Take $a=\sqrt{K_*}$ for the smallest product in the interval.
The checker verifies
\[
 d\le a,\qquad (3+\sqrt3)a\le R+3d,\qquad
 (1+\sqrt3)a\le 2d+e .
\]
Thus a ball of radius $a$ centred at $(d-a,d-a,d-a)$
lies in the octahedron. Its support is at most
$a\sqrt{1+2v'^2}-(a-d)(1-2v')\le d+ev'$ by convexity
and the tests at zero and one.

The difficulty occurs if two forms are assigned opposite signs
on the same axis. Choose such an axis $x$. For each sign $\epsilon=\pm1$
take an assigned form of least support, called its anchor. Orient $x$
so their levels satisfy $t_+\le t_-$. Order and orient the other axes
so the remaining form $f$ has $f_2\ge |f_3|$, with $f_2=1$ if assigned
transversely.
On a rectangle $t_\epsilon\in[l_\epsilon,u_\epsilon]$ take an ellipsoid
of semiaxes $a,b,b$ with $a=K_*/b\le b$ centred at $(-h_0,-k,0)$, $k\ge0$.
Require
\begin{align*}
 \sqrt{a^2+2b^2}+|h_0|+k&\le R,\\
 \sqrt{a^2+2b^2t^2}-\epsilon h_0+kt&\le d+et
                   \quad(t=l_\epsilon,u_\epsilon).
\end{align*}
These ensure the first five tests and, by convexity, both anchor tests.

For the remaining form $f$ if assigned transversely, put
\[
 m_\epsilon=\frac{e(1-u_\epsilon)}{1+u_\epsilon},\qquad
 c_\epsilon=d+e-m_\epsilon .
\]
Then $h(f)\ge m_\epsilon+\epsilon c_\epsilon f_1$.
Indeed, for $u_+<1$ add $(1-f_1)/(1+u_+)$ times the positive anchor.
The new first entry is nonnegative and at most the second, so the
support is at least $(d+e)$ times the first entry. Subtract the added
multiple of $d+eu_+$ by subadditivity. For $u_+=1$ the bound
$h(f)\ge(d+e)f_1$ holds directly. Reflection proves the other sign.
The two affine bounds in $f_1$ have opposite slopes. Minimize
their maximum on $[-v',v']$ by taking their crossing if it belongs
to the interval and the nearer endpoint otherwise. It follows that
$h(f)$ dominates the maximum of
\[
 d+ev',\qquad \frac{c_+m_-+c_-m_+}{c_++c_-},\qquad
 m_+-c_+v',\qquad m_--c_-v' .
\]
At the first $v'\in[0,1]$ where $d+ev'$ attains this maximum and
at one, test
\[
 \sqrt{b^2+(a^2+b^2)v'^2}+|h_0|v'-k\le d+ev'.
\]
Monotonicity up to the first point and convexity thereafter suffice.

If the remaining form is assigned to $\epsilon x$, its support
is at least $d+e\max(t_\epsilon,v')$ by choice of anchor.
Compare $\sqrt{a^2+2b^2v'^2}-\epsilon h_0-kv'$ with this bound.
Convexity on both pieces reduces to $0,t_\epsilon,1$.
The first two follow from the anchor test at $t_\epsilon$,
the last from the transverse test at one.

This reduces placement to inequalities in just two levels,
independently of the directions of the planes. The file \texttt{placements.py} checks the twelve consecutive intervals
in $10^6\delta$ from zero through $10000$. For intervals beginning at $1000$ or more, the first
triple suffices for both, since then all three increased constants
for the second are at least as large as those for the first.
The $339$ rectangles in \texttt{placements.csv} cover all ordered
level pairs in their respective cases. Cutting at each first-coordinate
endpoint, the checker verifies on each strip $[l,u]$ that the rectangles
spanning it cover $[l,1]$ in the other coordinate.
For every placement it checks the prescribed product and $b/10$
against \texttt{axes.csv}, with $b=a$ for balls. Undoing the factor ten
proves the second assertion of Proposition~\ref{prop:enclosure}.

\section{Covering in the metric of the ellipsoid}\label{covering}

We are left with the following question. Can a convex set $C$ with
lattice-free interior contain one of the ellipsoids constructed in
Proposition~\ref{prop:enclosure} and have the eight prescribed contacts?
The ellipsoid alone will usually force a lattice point. In the remaining
cases we use a simple observation. We may move the ellipsoid towards
any contact, provided that we decrease its size in the same proportion.

We need even the boundary of the ball to be in the interior of $C$.
For this reason contract the ellipsoid about its centre by the
rational factor $\lambda_0=.999999$.
Apply a linear transformation taking the contracted ellipsoid to a
closed unit ball and choose a lattice point as the origin. Write
$\Lambda$ for the resulting lattice. The ball lies in $\operatorname{int}C$.
In this metric denote by $D$ an upper bound for the squared diameter
of the polytope enclosing $Y$, by $O$ an upper bound for the square
of its largest doubled area in orthogonal projection, and by $V$
an upper bound for the squared covolume of $\Lambda$.

\subsection{The projection determined by two short forms}

Take a shortest nonzero $g\in\Lambda^*$ and a shortest $h\in\Lambda^*$
independent of $g$. They generate a saturated sublattice. Indeed,
otherwise we could find a nonzero dual vector in their plane with
both coefficients of absolute value at most $1/2$. By primitivity of $g$ it would be
independent of $g$, and by the triangle inequality shorter than $h$
(with strictness also when both coefficients have modulus $1/2$).
We may therefore complete this pair to a basis. In applying
Lemma~\ref{lem:frame}, however, the third minimum refers to any
third independent form, with no basis condition.

Identify the orthogonal projection onto this plane with the map
$x\mapsto(g(x),h(x))$. Its image on $\Lambda$ is $\mathbb Z^2$.
To describe the induced metric, write
\[
 h=\beta g+\eta,\qquad \eta\perp g,\qquad
 p=|g|^{-2},\quad y=|\eta|^{-2},\quad q=|h|^{-2}=\frac{py}{p+\beta^2y}.
\]
Minimality of $h$ and a choice of sign give $0\le\beta\le1/2$.
The squared length of a projected vector with coordinates $(a,b)$ is
\[
                 \mathcal Q_\beta(a,b)=pa^2+y(b-\beta a)^2 .
\]
In particular $\sqrt{py}$ is the covolume of the projected lattice.
Let $\sqrt e$ be the length of a primitive step in the kernel, i.e.\ a
generator of $\Lambda\cap\ker g\cap\ker h$.

\begin{lemma}\label{metric:bounds}
Let $m_0=60$ in the six-vertex case and $m_0=63$ in the tetrahedral
case. Then
\begin{gather}
 (1-\beta^2)y\le p\le D/49,\qquad m_0^2py\le O,\qquad
 pye\le V,\qquad e\le 2y, \label{metric:constants}\\
                    4<p+q+\min(q,e).\label{metric:cover}
\end{gather}
If $64p>D$, we have in addition
\begin{equation}\label{metric:ends}
 49p+y(1+\operatorname{dist}(7\beta,\mathbb Z))^2\le D .
\end{equation}
\end{lemma}

\begin{proof}
The first two inequalities follow from $q\le p$ and $7\le w_g(Y)
\le\sqrt D\,|g|$. Apply Lemma~\ref{lem:shadows} to the projection
and multiply the two covolumes in the plane and in the kernel.
To prove $e\le2y$, complete $g,h$ to a dual basis. The third vector
has normal component of length $1/\sqrt e$. Subtracting integer
multiples of $h$ and then of $g$ makes the squared planar component
at most $(1/y+1/p)/4$. The new vector has squared length at least
$1/q$, whence
\[
 \frac1e\ge\frac{3}{4y}-\frac{1/4-\beta^2}{p}
 \ge \frac1{2y}.
\]
Every dual vector outside this plane has squared length at least
$\max(1/q,1/e)$. As a closed unit ball misses the lattice,
Lemma~\ref{lem:frame} implies \eqref{metric:cover}.

Finally, if $64p>D$, then $w_g(Y)=7$, so the two extreme faces are
facets. The form $h$ takes at least two distinct integer values on the
vertices of each. Thus the differences of vertices from bottom to top
include two with $h$-values differing by at least two. One of these
values differs from $7\beta$ by at least
$1+\operatorname{dist}(7\beta,\mathbb Z)$, by considering their midpoint
if the difference is two, and half the difference otherwise. Apply
$\mathcal Q_\beta$ to this projected difference.
\end{proof}

\subsection{Moving the ball towards a contact}\label{sec:onecontact}

We use the same observation both for an integral layer and for a line
over an integral point of the projected plane.

\begin{lemma}\label{metric:mix}
Let $\pi$ be an orthogonal projection with lattice image $\pi(\Lambda)$.
Suppose the lattice in its kernel has covering radius at most $\sqrt R$.
Write $c$ for the projection of the centre of the unit ball, and $w,z$
for the projections of any two contacts, possibly equal. For any
$a\in\pi(\Lambda)$ and $u,v\ge0$ one has
\begin{equation}\label{eq:twocontacts}
 \big|c-a+u(w-a)+v(z-a)\big|^2+R(1+u+v)^2>1 .
\end{equation}
\end{lemma}
\begin{proof}
Mix the ball and the two contacts with weights proportional to $1,u,v$.
The resulting ball has radius $1/(1+u+v)$ and lies in
$\operatorname{int}C$. The opposite inequality would give in the
fibre over $a$ a closed ball of radius at least $\sqrt R$. Since the
lattice in this fibre is a translate of the kernel lattice, this is
impossible.
\end{proof}

We first project to the $g$-coordinate. We may take $R=(y+e)/4$,
rounding first the $h$-coordinate within the layer and then in the
common kernel. All estimates remain valid if $p,y,e$ are replaced by
upper bounds. Translate so that the centre coordinate $c$ lies in
$[0,1]$. Assume $R<1$ and set
\[
 d=\sqrt{(1-R)/p},\qquad
 \Phi(j)=\max_{0\le u\le1/\sqrt R-1}
 \left(j(1+u)+\sqrt{(1-R(1+u)^2)/p}\right) .
\]
Here $j$ is a positive integer. Maximizing a linear functional on the
unit circle with first coordinate $\sqrt R(1+u)$ gives
\[
 \Phi(j)=
 \begin{cases}
 j+d&\text{if }j^2p(1-R)<R^2,\\
 \sqrt{1/p+j^2/R}&\text{otherwise}.
 \end{cases}
\]
Taking $u=v=0$ in Lemma~\ref{metric:mix} gives $d<c<1-d$.
If there is a contact of height $k\ge2$, then
\begin{equation}\label{metric:height}
                   c< k-\Phi(k-1)\le 2-\Phi(1).
\end{equation}
Indeed, use the layer $a=1$ and put $v=0$. Starting at $u=0$,
the quantity $1-c-u(k-1)$ must stay strictly above
$\sqrt{(1-R(1+u)^2)/p}$ by continuity. The last inequality follows
since $\Phi(j)-j$ is nondecreasing. Thus if $k-\Phi(k-1)\le d$,
all contact heights are in $[2-k,k-1]$, by reflection. The same
argument for $h$ replaces $(p,y)$ by $(q,p+\beta^2y)$, as one sees
by completing the square in $\mathcal Q_\beta$.

\subsection{Using the projected contacts}\label{sec:pair}

We now use the plane with metric $\mathcal Q_\beta$ and $R=e/4$.
Translate the centre into the unit square. Call a form \emph{short}
if its width on $Y$ is at most ten. By
Proposition~\ref{prop:binary}, a short form takes values of range at
least two on the contacts. After reflecting the corresponding
coordinate about $1/2$, some contact therefore has coordinate at least
two. Each reflection changes the sign of the shear $\beta$.

\smallskip
\noindent\emph{One short form.}
Suppose $g$ is short, \eqref{metric:height} excludes heights
$k\ge3$, and $4p+49e\le36$. We have a projected contact $(2,j)$.
After reflecting the second coordinate if necessary we may take
$\beta\ge0$. Write $(c_1,c_2)$ for the projected centre. We claim
\[
                         -16\le j\le17.
\]
Indeed, apply \eqref{eq:twocontacts} with $v=0$ over integral pairs
of first coordinate one. For $1-c_1\le u\le1-c_1+1/3$ we have
$p(1-c_1-u)^2+e(1+u)^2/4\le1$. Hence the second coordinate which
annuls the shear term,
\[
              \frac{c_2+uj+\beta(1-c_1-u)}{1+u},
\]
cannot be integral. Its two endpoint values differ by less than one.
Subtracting gives
$|j-c_2-\beta(2-c_1)|<3(2-c_1)(2-c_1+1/3)\le14$.
Since $0\le c_2+\beta(2-c_1)\le2$, this gives $-14<j<16$.
We allow the slightly larger range above in the verification.

\smallskip
\noindent\emph{Two short forms.}
Suppose $g,h$ are short and the layer argument bounds the contact
heights in both coordinates. Reflect independently so that there are
projected contacts $w,z$ with $w_1\ge2$ and $z_2\ge2$. We try every
such pair in the resulting rectangle, including $w=z$, for both signs
of the shear. There is one useful further restriction. If
$w=(2,0)$ and $z=(0,2)$, the two even-even projections have already
been used, since each parity occurs twice in the projection. If the
sum of the reflected coordinates is short, there must be a third
projected contact outside the strip $1\le x_1+x_2\le2$. Try each
remaining possibility for this contact and apply
Lemma~\ref{metric:mix} with either of the first two.

\smallskip
\noindent\emph{Testing a rectangle of centres.}
For a fixed target $a$ the left hand side of \eqref{eq:twocontacts}
is jointly convex in $c,u,v$. It suffices to contradict the inequality
at the four corners, allowing different coefficients at each corner.
For each choice of coefficients we check both endpoints of the signed
shear interval, which suffices by convexity in the shear. We use only
the two contacts and their midpoint, taking
\[
 (u,v)=(0,0),\ (t,0),\ (0,t),\ (t,t),
 \qquad t\in\{1/20,2/20,\dots,10/20\}.
\]
These are just $31$ choices. They need not be optimal, since
a failed test never excludes a configuration. The choice $(0,0)$
makes sense even without any short form.

\subsection{Bounds for the two enclosures}\label{sec:tetra}

In the six-vertex case put $b(x)=\lambda_0(1+x/10)$. On each interval
$[a,t]$ for $\delta$ with consecutive endpoints
$0,.15,.4,1,2,\infty$ use
\[
 D=\frac{151.39}{b(a)^2},\qquad O=\frac{29000}{b(a)^4},\qquad
 V=\begin{cases}
 t^2/b(t)^6&t<\infty,\\
 (40/27)^2/\lambda_0^6&t=\infty .
 \end{cases}
\]
Indeed $x/(1+x/10)^3$ increases up to $x=5$, with maximum $40/27$.

In the tetrahedral case take a row $(l_*,x_*,K_*,L_*,H_*)$ of
\texttt{axes.csv} from Proposition~\ref{prop:enclosure}. The contracted
semiaxes $i,j,j$ with $i\le j$ satisfy
\[
 k:=ij=\lambda_0^2 K_*/100,\qquad L:=\lambda_0 L_*\le j\le H:=\lambda_0 H_* .
\]
Use
\[
 D=(H/k)^2+H^{-2},\qquad O=4/k^2,\qquad
 V=\left(\frac{x_*/10^6}{kL}\right)^2 .
\]
Indeed the longest edge in the new metric has squared length
$(j/k)^2+j^{-2}$, increasing for $j\ge\sqrt k$. The projection
bound follows from the projection formula in Section~\ref{projections} and the covolume is
$\delta/(kj)$.

\subsection{The finite verification}\label{sec:eucover}

The order of the tests reflects the geometry. We first use the
covering radius. When its bound is too large, we look for one or two
forms short enough for Proposition~\ref{prop:binary}. In each such
direction a contact beyond the nearest two planes gives us room
to move the ball.

For each of these $5+13$ inputs we exclude all possible triples
$(p,y,\beta)$. We give the details to specify exactly which inequalities
need to be checked in \texttt{metric/verify.cpp}.

By \eqref{metric:cover} and $q\le\min(p,y)$ we have
$p>4/3$ and $y>(4-p)/2$. Thus we start with
\[
      [4/3,D/49]\times[0,4D/147]\times[0,1/2].
\]
On a box $[l,p_0]\times[u,y_0]\times[r,b]$ increase $u$ to at least
$(4-p_0)/2$ and decrease $y_0$ using
\[
      y\le \min\left(\frac{p_0}{1-b^2},\frac{O}{m_0^2 l}\right).
\]
If $64l>D$, use also \eqref{metric:ends} with $p$ replaced by $l$
and the distance from $[7r,7b]$ to $\mathbb Z$. Discard empty
boxes and use
\[
 \frac{lu}{l+b^2u}\le q\le q_0=\min\left(p_0,\frac{p_0y_0}{p_0+r^2y_0}\right),
 \qquad e\le E=\min\left(2y_0,\frac{V}{lu}\right),
\]
omitting the last fraction if $u=0$.

First test \eqref{metric:cover} with the upper bounds and apply
Lemma~\ref{metric:mix} to the ball alone. To certify that $g,h$ are
short it suffices to have lower bounds strictly above $D/121$ for
$p,q$, respectively. For the additional sum test, use $h+g$ when
zero or two coordinates have been reflected, and $h-g$
otherwise, up to sign. Their squared widths are bounded by
$D((1+b)^2/l+1/u)$ and $D((1-r)^2/l+1/u)$ respectively when $u>0$.

Use the tests for two short forms and for one short form whenever
applicable. For each required height bound try $2\le k\le21$, with
inputs $(p_0,y_0,E)$ and $(q_0,p_0+b^2y_0,E)$ in the two orders.
Restrict the centre coordinates by \eqref{metric:height} and $c>d$
in the directions with a required high contact. In the plane the
targets are the four integral corners of the square. For any one
contact $w$ we also try the nearest integral pairs to the points at
fractions $j/N$ along the segment from $(1/2,1/2)$ to $w$, where
$0<j<N=\max_i|w_i|$ and ties are rounded away from zero.

All calculations are rational. Lower bounds on square roots are
rounded down to six places. In the planar tests we round the metric
bounds, shear interval and centre rectangle outwards to four places.
If necessary bisect the centre rectangle along a longest side to depth
fourteen, or ten for the ball alone. Contact choices already excluded
remain excluded under subdivision. If the tests are inconclusive,
bisect the metric box along a longest side, counting the shear with
weight four. Both children of any subdivision must pass. Reaching
depth thirty in the metric boxes without exclusion would be a failure.
The verification excludes all inputs, visiting $853$ boxes for six
vertices and $5423$ for the tetrahedron.

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
Suppose that $Z$ is missing. By Section~\ref{found} and
Lemma~\ref{degree-found} we may assume that $Q$ is three-dimensional.
Proposition~\ref{small-closed}, Proposition~\ref{pr:triangle} and
Section~\ref{six:sec:sixproof} imply $n\ge7$ and show that every integral form
of width seven has two extremal facets. The sweep and
Proposition~\ref{prop:four} give exactly eight inequalities in
Section~\ref{sec:contacts}. Their enlargement has lattice-free interior.
Its contacts satisfy Proposition~\ref{prop:binary}. By
Proposition~\ref{prop:enclosure} one of the two enclosures must exist.
In either case the calculation just proved contradicts
Lemma~\ref{metric:bounds} or Lemma~\ref{metric:mix}.
\end{proof}

\subsection*{Acknowledgements}
I used OpenAI's Astra 6.3 extensively in this project, to develop
mathematical ideas, to find and check arguments, to write and run
the computations, and to help prepare the manuscript.
The collaboration on this proof extended over roughly two weeks
in December 2026, measured in elapsed calendar time. No estimate
of model computation time is intended.
The supplementary files contain the mathematical verifiers and their
data. They can be used without access to an AI system.

\appendix
\section{Local calculations}\label{app:local}
The conventions for continuing an edge at a smooth vertex are given
in Section~\ref{local-steps}. We specify below which configurations
to start with and what is required to stop. Bounds used only in
searching for witnesses do not restrict the polytopes under
consideration.

\subsection{The mesh bounds}\label{mesh-check}
For Lemma~\ref{mesh} the width lower bounds in the two rows are
five and seven, respectively. In the second row we use also the
hypothesis on equality. Recall that $\mu=3/7$.

Sort the side norms as $s\le t\le u$, with $s$ on the first axis.
Taking $p$ at the intersection of the first two sides shows that failure requires $s+t>\rho$. Hence the chord lengths on
$e_1,e_2,e_2-e_1$ are strictly below $U,S,S$, respectively, for
one of the pairs below. Indeed $s>\rho-\mu$, $t>\rho-s$ and $t>\rho/2$. The breaks for $s$ are $1/5,7/30,1/4$,
omitting $7/30$ in row one. At each break use the interval ending
there, and after the last break use $t>\rho/2$.
\[
\begin{array}{c|cccc}
1 &(35/6,5/2)&(5,20/7)&(4,10/3)&\\
2 &(7,35/13)&(5,210/71)&(30/7,28/9)&(4,7/2)
\end{array}
\]

The primitive lines are spanned in cyclic order modulo sign by
\[
 (1,0),\ (1,1),\ (0,1),\ (-1,2),\ (-1,1),\ (-2,1).
\]
The program \texttt{facets.py} takes subsets using at most one of
the second, fourth and sixth lines, including
either or both signs, with consecutive determinants one and all signed
triangle steps in the signed primitive hull. Enumerate lengths as
above, solving the last two by closure. Quotient by translation,
negation and $(x,y)\mapsto(x+y,-y)$, which preserve the distinguished
line and the triangle up to translation and sign. At height one shear
the lift of the first vertex to the origin horizontally and enumerate
displacements in the same cyclic order, of lengths zero through six.
Indeed consecutive lifts are on the same shifted side line with the
previous side slack nondecreasing. Their extremes in each old side
normal are given by the corresponding lifted corners. If the original
width in that normal was less than the row threshold $5,7$,
the lifted width must increase. Otherwise expressing the two supports
using adjacent smooth side normals gives integral slopes, and
subtracting the lower slope times height gives too small a width
on all of $P$. The program \texttt{seeds.py} records as initial supports the base and each side line
continued through its lifts. Discard if the hull of the known
differences contains a forbidden chord vector. One may include both
signs of each primitive direction divided by $\mu$ and the guaranteed
edge chords above in that hull. If a partial lift already violates
a cap, increasing its length cannot help, since the old endpoint
lies on the longer segment.

\emph{Verification.}
For each strict chord cap $c$ on $v$, separation of $cv$ from $P-P$
gives a linear form taking value one on $v$ or $-v$ and of width below $c$.
Use the charts
$x+ay+bz,y+ax+bz,x+a(x+y)+bz,x+a(y-x)+bz$
for the two axes and the two diagonals. The range $[-10,10]^2$
suffices since the three unit vectors belong to $P-P$ and $c<8$.
The program \texttt{branches.cpp} clips the parameter square by the width bounds on every ordered
pair of known sites, rejecting when no strict slack is available
for the new bound. Keeping earlier cuts closed is harmless.
For the primitive-step and square tests use the cap $7/3$
at threshold $5$, with both diagonals tested simultaneously in
the square case. The first test starts with the endpoints of
the unit edge, the three coordinate inequalities and the opposite
support $x\le1+y+bz$ for $b=-1,0,1$. The second starts with
the four unit square vertices at $z=0$ and the five inequalities
$z\ge0$, $0\le x,y\le1+z$. For the triangle tests also stop when the hull of
known sites contains both signs of the triangle scaled by $1/\rho$,
up to translation. Enumerate the supporting planes by triples of sites.
For each sign the possible translations form a bounded polyhedron
given by enforcing each inequality on all three points. Test
vertices by solving triples of equations. The continuation procedure
of Section~\ref{local-steps} uses tail thresholds $7-m$ raised to
the lower bounds if necessary. The numbers of initial triangle
records are $16,5,35$ in row one and $17,5,89,35$ in row two.
All cases pass. The local computation only uses implications
from the chosen edge, so neither the order of the edges tried nor
the rule used to select one affects exhaustiveness.

\subsection{Integer sections}\label{layer-check}
For Lemma~\ref{local-sections}, reverse height for $(5,3)$ in the
first two parts. This does not change $b,c$ and preserves the
parities of $\beta,\gamma$ on a jump. Start in the nonnegative
octant at the origin with
\[
 0\le k<n,\quad r\in\{1,2\},\quad
 -2\le\beta,\gamma\le2,\quad \gcd(r,\beta,\gamma)=1 .
\]
Keep $0\le t\le n$, treating an end inequality as an actual facet
exactly for the chosen facet ends. Allow either end to be an edge
subject to the table, never both. At every known vertex enforce
the step bounds, excluding a jump touching an end, and require
both ascent and descent at interior heights. At each end the number
of nonhorizontal outgoing steps is its codimension. For the parallel
jump test with $\beta$ odd, a vertex on $c=0$ maximizing $b$ there
must have an incident step preserving both $b,c$. Indeed the second
edge parallel to the $a$-axis maximizes $b$. This is tested whenever
the two incident facet steps have nonpositive $b$-increments.

Use the continuation of Section~\ref{local-steps}. For a step of
nonzero rise, the coefficients $A,B$ are between $-4$ and $4$
because adding the corresponding multiples to the two transverse
steps must leave their rises in $[-2,2]$. For horizontal steps use
the tail threshold $5-m$ increased to the necessary lower bound.
Slice the convex hull of known sites by taking sites on the level
and crossings of all pairs bracketing the level. Project to $(b,c)$,
which determines $a$. Compute the planar convex hull by monotone
chains and keep the integral pairs in $[0,17]^2$ in this hull giving
integral $a$. This finite box is only used to find witnesses.
For $W_i$ count points on successive levels of $c$ or $b+c$ until
two occur together. Before this, each positive required level must
have at least one. For $c=m$ the congruence is
$\gcd(r,\beta)\mid i-k-\gamma m$, and for $b+c=m$ replace
$\beta$ by $\beta-\gamma$. At $m=0$ nonnegativity and the lattice
hull give the assertion whenever the half-plane meets $X_i$.
There is one more automatic case. If $\beta\ge0$, $\gamma<0$
and $i\le k+\gamma m$, then any point of $P_i$ with $c\le m$
must have $c=m$, by $i=k+ra+\beta b+\gamma c$. Thus if $X_i$
meets that half-plane, one of its lattice vertices is on the line.

In part 4 with $\beta=1$ and $k\ge2$ every other jump in $c=0$
is parallel to the first, so the same test at the maximum of $b$
applies. Indeed its ascending primitive step $(A,B)$ satisfies
$2A+B=2$, hence $A$ is odd and $4$ divides $B$. Its endpoints
have $0\le b\le5-k\le3$, giving $B=0$.

The program \texttt{layers.cpp} implements the tests. In order,
test numbers $0,1$ verify the first part, $2,3,4$ the three
conditions in the second, $8$ the third, $9,7,6$ the fourth,
and $10$ the fifth by comparing all recorded pairs. For $(4,1)$
we omit test $0$, as the assertion used there holds at the lower
vertex of the jump. Indeed every jump at width four goes from
level one to level three.
Unsuccessful searches for the required points entail further
branching. Every case passes.

\subsection{The increasing walk}\label{app:walk}
We give the verification for Proposition~\ref{prop:binary}.
For each of the four widths try every $R,a,b,h$ in the bounds
there. The following single test in \texttt{geometry/binary.cpp} applies for
$w=7,8,9,10$. Start at the origin with the coordinate basis. At each
visited vertex $p$ keep the three tangent inequalities and the sites
one step away. Require every recorded site in the resulting set $B$,
including the visited vertices, to satisfy every recorded inequality
and $0\le r\le w$.

Cyclically order the steps $d,e,f'$ with a largest $r$-gain first,
taking the first maximizer in the current order. At a nontop vertex
this gain is positive. Try all integral edge lengths $j\ge1$ with
$r(p+jd)\le w$. At $p+jd$ the new ordered basis has the form
\[
 -d,\quad f'+u d,\quad e+t d,\qquad
       -j\le u,t\le2\lfloor3w/7\rfloor.
\]
Indeed the two shared facets fix the transverse steps modulo
$\mathbb Z d$ by smoothness. The old first slack takes values
$j+u,j+t$ on the new sites. The upper bounds follow from
$|\Delta r|\le\lfloor3w/7\rfloor$ on old and new steps, which
we enforce. The walk terminates as height strictly increases.

For the largest recorded absolute step change $M_s$ in $s$, put
\[
 L=\max(7,\max_B s,\lceil 7M_s/3\rceil)\le W
\]
by the mesh bound. Discard if a recorded site has $r\ge m$
and $s\le1+\lfloor3L/7\rfloor$, contrary to \eqref{eq:cap}.
The site and tangent tests may be done before recursing, and
a forbidden site on the proposed edge excludes all longer edges too.

Whenever $r(p)\ge m$, close a copy of $B$ under taking integral
midpoints and apply the same discard rule. The added points belong
to $Y$ by convexity, and the process terminates since the hull is
bounded. The counts of surviving top vertices just before this
last test are $0,102,3919,2733$ in order of increasing $w$.
In every case the midpoint test finds a contradiction.

\section{Areas of planar images and restrictions}\label{app:area}

\subsection{Small images}
In Lemma~\ref{lem:shadows} write $A$ for the image polygon
$(f,g)(Y)$. Put $N=7$.
On any primitive side step of $A$ an integral form of width $w$
changes by at most $3w/7$ in absolute value, and by at most $w/N$
if the side meets an extremum of the form. Indeed a supporting face
of $Y$ projecting onto that side has an edge projecting onto a nonzero
multiple of the step. In the second assertion one can start at an
extreme vertex of this face and take an edge going away from the
extremum, unless the form is constant on the side. In smooth vertex
coordinates at an extremum the height above the minimum (or depth
below the maximum) is a nonnegative integral combination of the
coordinates, each of which reaches at least $N$. This proves the
sharper estimate. A facet at an extremum in $Y$ projects onto a side.

Consider all images of doubled area at most $T=62$.
Choose lattice coordinates $x,y$ such that $x$ has minimum width $m$
and the width $t$ of $y$ is minimal among integral shears by $x$.
The longest vertical chord has length at most $T/m$, by joining it
to both extreme faces. This length is the minimum width in $y+rx$
over real $r$, by supporting $A-A$ at the upper end of its vertical
diameter. Rounding $r$ costs at most $m/2$. Consequently
\[
 N\le m\le\sqrt{2T},\qquad m\le t\le T/m+m/2.
\]
The lower chain starts at $(0,0)$ and ends at $(m,l)$. If the end
segments have lengths $k,K$ (possibly zero), reflection in height
and translation make the upper chain a second lower chain from
$(0,0)$ to $(m,k-l-K)$. Each chain has strictly increasing slopes.
Its first and last primitive steps have horizontal increment one
since $m<2N$. Sum the determinants of consecutive points along each
chain, getting $u,v$. Every term is nonnegative by convexity, and
the doubled area is $m(k+K)+u+v$.

Here \texttt{enclosures.cpp} uses the step
bounds for $N=7$ and requires two end sides at width seven.
For $7\le m\le11$ it appends every primitive step with positive
horizontal increment and component bounds
$3m/7,3\lfloor T/m+m/2\rfloor/7$, times every positive integral
length up to the horizontal budget. It enforces the end increments,
vertical range and determinant bounds as it goes, reserving $2m$ of
the area budget for $m=7$. Join chains for every possible $k,K$
by the endpoint and area conditions above, computing $t$ by subtracting
the two chain minima from $k$. Test the widths, both step bounds
and the end conditions on $(0,1),(\pm1,1)$ and all primitive side
normals. A form with nonzero second coefficient has width at least
$t$. Indeed if its modulus is at least two the real shear bound gives
$2(t-m/2)\ge t$. The $137$ surviving ordered polygons
all have $m=7$ and doubled area at least $58$.

\subsection{The smallest enclosing polygon}\label{sec:enclosures}
\begin{proof}[Proof of Lemma~\ref{lem:shadows}]
Doubled area is integral for a lattice polygon. It therefore
suffices to consider the $137$ polygons above.
Fix $k=4$ or $6$. Among polygons $B$ of at most $k$ sides
enclosing $A$ choose one
of least area, then with fewest sides and finally with as many
sides as possible containing an edge of $A$. Call those sides flush.
Existence follows by compactness, since a fixed disk in $A$ and an
upper area bound control the distance to every vertex. All sides support $A$.
We use the classical midpoint condition for a circumscribed polygon
of least area, see \cite[\S2, p.~58]{Kuperberg} and the references
there. We only need that a nonflush side has a vertex of $A$ at its midpoint. Indeed rotate
about the contact. This is feasible in both directions. The derivative
of area up to sign is half the difference of the squares of the two
distances along the side from the contact to its endpoints, by the
two swept triangles.

These conditions determine the corners uniquely by linear equations.
For a flush side both endpoints lie on the given line, and for
a nonflush side their sum is twice the given vertex.
If there were a nonconstant affine motion preserving the equations,
it would preserve area. For cyclic corners $q_i$ the derivative of
doubled area is
\[
  \sum_i\det(q'_i+q'_{i+1},q_{i+1}-q_i)=0
\]
term by term. Small motions preserve strict convexity and containment,
since all contacts on moving lines are fixed midpoints and all
other vertices of $A$ are strictly on the inside of those lines.
By boundedness a first limiting position is reached, with fewer
sides or another flush side, a contradiction.

Thus \texttt{enclosures.cpp} need only select distinct marks in cyclic
order from the alternating list of vertices and edges of $A$.
Consecutive marks in that list cannot both be selected, since a
midpoint cannot lie on another side. Between successive flush lines
the corners are related by successive reflections about the marked
vertices. Intersect the first line with the inverse image of the
second, discarding singular systems. With no flush lines solve the
cycle of reflections directly, discarding even cycles.
Require nonzero sides and all corners of both polygons on the left
of each oriented side, allowing equality. Sum consecutive determinants
exactly. For three through six sides this gives doubled area at
least $60$, checking five and six only when $A$ has doubled area
below $60$.
For three and four sides the sharper lower bound is $63$.
There are $1\,327\,704$ lists altogether, of which $136\,826$ pass the
intersection and orientation tests. Corners are represented by
homogeneous integer coordinates and all areas are compared as
rational numbers.
\end{proof}

\subsection{The restriction of two forms to a facet}
\begin{proof}[Proof of Lemma~\ref{lem:facetdet}]
It suffices by homogeneity to treat forms of width one.
Start at any vertex of the facet in smooth coordinates with the facet
at $z=0$. Each restricted form belongs to $[-1,1]^2$ by the two
unit steps in the facet. A horizontal chord $d$ imposes the strip
$|u(d)|\le1$ on a possible restriction $u$. Use differences of
sites at the same height and, for sites $a,p,b$ with $a_z>p_z>b_z$,
the chords
\[
  \frac{(p_z-b_z)(a-p)+(a_z-p_z)(b-p)}{a_z-b_z}.
\]
These join $p$ to the point of its height on $[a,b]$. Clip the square
by these strips. Stop if the determinant bound holds for every pair
of vertices of the remaining polygon, which suffices by bilinearity.

Use the continuation of Section~\ref{local-steps} from the octant and
origin with width lower bound seven. Take the tail threshold $5-m$
raised to the necessary lower bound. This additional test in
\texttt{polar.cpp} closes in $83\,608$ calls at depth at most eleven.

Here a chosen edge needs only one complete list of alternatives.
Skip edges with $m\ge5$ and abandon lists at 500 entries. Of the
complete lists take one minimizing the size plus 50 times the sum
of the heights of the starting vertex and last known point on the edge.
Failure to find a complete list is failure of verification.
At each of the $77\,534$ successful determinant tests the program
also forms the convex hull of the signed chords and computes the polar
vertices again from its edges. The horizontal unit steps are included.
\end{proof}

\section{Four separating directions}\label{sec:four}
\begin{proof}[Proof of Proposition~\ref{prop:four}]
Suppose four such forms exist. Label the mesh vertices by such forms. Even weak labels give the
original degree, since a mesh triangle fits in a translate of
$\operatorname{int}Y$, and hence all old and new labels there are
positive on one translation vector. Thus the four forms positively
span and have a unique positive dependence up to scaling.
Multiply the slacks $h_Y(g)-g$ by its coefficients, normalized so
the resulting functions $b_i$ sum to $s$, where $s=7/8$. Identify the affine
space with $\mathbb R^3$ by writing
\[
 b_i=s/4+v_i\cdot X/2,\qquad
 v_i\in\{\pm1\}^3,\quad \prod_j v_{ij}=1.
\]
Thus $Y$ lies in $sS$ for the tetrahedron $S$ of vertices $v_i/2$.
Write $L$ for the difference lattice after this change of coordinates.
Every $0\ne f\in L^*$ has $w_f(S)\ge8$, where $w_f(S)$ is the sum
of the two largest absolute entries. Our aim is to find an affine
lattice point of $Q$ with $\|X\|_1<s/2$. It has all $b_i>0$.

\subsubsection*{Support from the four triangles.}
Every triple of labels occurs since the four forms give a tetrahedron
containing zero in its interior, and the label map to its boundary
has odd degree. In fact an interior point of the corresponding face
has one preimage in each triangle with these labels and none elsewhere,
so their number is odd. For a form $f$ with absolute entries $A\ge B\ge C$
in decreasing order and $\epsilon=\operatorname{sign}(f_1 f_2 f_3)$, we claim
\begin{equation}\label{eq:foursupport}
 h_Q(f)\ge dA+\beta B-\gamma\epsilon C,\qquad
 (d,\beta,\gamma)=
 (1/16,5/16,1/16).
\end{equation}
Reindexing the four vertices for this calculation, order the losses $p_i=h_S(f)-f(v_i/2)$ decreasingly. They are
$A+B,A+\epsilon C,B+\epsilon C,0$ by direct evaluation.
On a triangle labelled $1,2,3$ the vertex labelled $1$ satisfies
\[
 b_1\le0,\qquad b_1+b_2\le s\mu,\qquad
 b_1+b_2+b_3\le s\rho.
\]
The second inequality uses the step to label $2$. For the third
the triangle fits in a translate of $s\rho S$, whose lower bounds
on the three active slacks are nonpositive. Subtracting these
bounds for all four slacks leaves nonnegative entries of sum
$s\rho$. Thus $\sum p_i b_i\le s\mu p_2+s(\rho-\mu)p_3$.
Since $f(X)=s\sum p_i/4-\sum p_i b_i$, this gives
\eqref{eq:foursupport}.

\subsubsection*{A common family of centred ellipsoids.}
Let $t$ be the minimum of the support function of $Q$ on the boundary of the
dual unit cube, so $t\ge d$. By a signed permutation preserving sign
products take the minimizing point on $f_1=1$. Put $e=\beta-\gamma=1/4$.
We will use centred ellipsoids with semiaxes $a,b,b$, $0<a\le b$.
Write $D=\operatorname{diag}(a,b,b)$ and let $x_1\ge x_2\ge x_3$
be the reciprocals of the successive minima of $DL^*$. Put
\[
 A_0=63/(2s^2),\quad \delta=\det L,\qquad
 U=\frac{a^{-2}+b^{-2}}{64},\quad
 H=\frac1{A_0ab},\quad J_\delta=\frac{\delta}{ab^2}.
\]
Then
\begin{equation}\label{eq:fourproducts}
 x_1^2\le U,\qquad x_1x_2\le H,\qquad x_1x_2x_3\le J_\delta.
\end{equation}
The first bound follows from $w_f(S)\ge8$ by Cauchy's inequality.
For independent $f,g\in L^*$ we have $|f\times g|\ge A_0$.
Indeed $sS$ has projections of doubled area at most $2s^2$
by the projection formula in Section~\ref{sec:support}.
Use Lemma~\ref{lem:shadows} on a basis of the saturated span,
whose cross product can only be smaller. The area multiplier of $D$
is at least $ab$. The last bound is the determinant inequality.

We shall use the following elementary observation.
For two lists of positive numbers, the first decreasing, suppose that the products
of the first $k$ terms of the first list are at most the corresponding ones
of the second for every $k$. Then the same comparison holds for the sums.
Indeed for the logarithms $a_i$ of the first list, $\sum(a_i-t)_+$
is the largest initial sum of the $a_i-t$, including the empty sum.
The corresponding maximum for the second list is bounded by the
sum of all its positive parts, whatever the order of that list.
Integrate against $e^t\,dt$ on the real line, using
$\int_{-\infty}^{a}(a-t)e^t\,dt=e^a$.

We can thicken $Q$ by the $\ell_1$ ball of radius $10\delta$
without adding any sites. Indeed the minimizing face of $Y$ for
each primitive outer facet normal $f$ of $Q$ is a facet by
compatibility. Hence $\delta\|f\|_\infty\le s^2/8$ by
\eqref{eq:restriction} applied to pairs of coordinate forms.
The support gain is at most $10s^2/8<1$ and the levels are integral
on the coset relative to the supporting level.

We first inscribe an ellipsoid in
$Q\cap\{\|X\|_1<s/2\}$.
When $t$ is small, some direction on the face $f_1=1$ leaves little
room for a ball. We shorten the first semiaxis to allow more room
along the other two. The ten rows $(i,j,u,v)$ of
\texttt{bands.dat} specify consecutive intervals
$[l,r]=[i,j]/2000$ beginning at $d$, and axes
$(a,b)=(u,v)/10^5$. Extend the last interval to infinity.
Require $a^2+2b^2<(s/2)^2$. On $f_1=\pm1$ write
$z=\max(|f_2|,|f_3|)\le1$. By \eqref{eq:foursupport} it suffices
to check
\[
          \sqrt{a^2+2b^2z^2}\le\max(l,d+ez)
\]
at the endpoints and breakpoint, by convexity. For the last row
$a=b$ and this test applies on all faces. For the other rows
we use the extra information supplied by a minimizing direction.

On a transverse face take $f=(\sigma x,1,\psi z)$ with signs
$\sigma,\psi$ and $0\le x,z\le1$, using exchange and simultaneous
reversal of the last two axes. The support is bounded below by
the maximum of the following four affine functions
\[
 l,\quad d+\beta x-\gamma\sigma\psi z,\quad
 d+\beta z-\gamma\sigma\psi x,\quad
 d+\beta-\gamma\psi z-(1-\sigma x)c,
\]
where
\[
          c=d+\frac{2(r-d)}{1+(r-d)/(\beta+\gamma)}.
\]
Indeed the first three follow directly from the definition of $t$
and \eqref{eq:foursupport}. For the fourth, a minimizing point
$p_*=(1,w,k)$ satisfies
\[
  \max\{|\beta w-\gamma k|,|\beta k-\gamma w|\}\le r-d<e
\]
by the same estimate, separating the two possible signs of $wk$.
On this parallelogram $1-w>0$ and
\[
 \frac{r-(d+\beta)w+\gamma k}{1-w}\le c.
\]
Indeed a ratio of affine functions with positive denominator attains
its maximum at a vertex. The vertices are
$\pm(q,q),\pm(z_*, -z_*)$, where $q=(r-d)/e$ and
$z_*=(r-d)/(\beta+\gamma)$. The maximum occurs at $(-z_*,z_*)$.
Add $\theta p_*$
to $f$, where $\theta=(1-\sigma x)/(1-w)$. The first two entries
become $v'=1+\theta w=(1-\sigma xw)/(1-w)>0$. By \eqref{eq:foursupport} and $d=\gamma$,
the support there is at least $(d+\beta)v'-\gamma(\psi z+\theta k)$
even if the third entry has largest modulus. Subtract $\theta r$
by subadditivity. Compare
$\sqrt{a^2x^2+b^2(1+z^2)}$ with the maximum of the four functions
at all intersections of equality lines and square boundaries
in the square, including intersections of two equality lines.
These contain the vertices of each region of affine dominance.

\subsubsection*{Covering in space.}
On every row $\sqrt{a^2+2b^2}\le1/3$. Put $\delta_0=1/250$.
If $\delta\ge\delta_0$, increase both axes by $5\delta_0$,
writing primes on the new quantities $a,b,U,H$.
The new ellipsoid lies in the thickening, since
$5\sqrt3<10$, and in the open $\ell_1$ ball of radius $s/2$.
For the new metric the sum of the squared reciprocal dual minima
is at most
\[
 \max(3H',U'+2H'^2/U')<4.
\]
Indeed if the first squared reciprocal exceeds $H'$, use convexity
of $x+2H'^2/x$ on $[H',U']$. Thus Lemma~\ref{lem:frame}
gives the desired site.

For $\delta\le\delta_0$ take $R_0=U$ on the last seven rows and
$R_0=1/\ell^2$, $\ell=.651$, on the first three. If $x_1^2\le R_0$,
the product bounds \eqref{eq:fourproducts} give
\[
 \sum x_i^2\le R_0+H^2/R_0+(A_0\delta/b)^2
                  <4(1+30\delta)^2 .
\]

For the strict inequality check zero and $\delta_0$,
since the square root on the left of it is convex.
The ellipsoid scaled by $1+30\delta$ lies in the thickening
and still has $\ell_1$ radius at most $1/3+10\delta_0<s/2$.
This again suffices. Thus only the first three rows with
$x_1>1/\ell$ remain. We now have a shortest transformed form
$Dp$ with $|Dp|<\ell$, and we may use
$B_0=1/\delta_0=250$, $J=1/(B_0ab^2)$
as lower bound on $\det L^*$ and upper bound on $x_1x_2x_3$,
respectively.

\subsubsection*{A narrow support forces a chain.}
It remains to consider $d\le t\le .085$.
Order the slacks so that
\[
 X_1=s/2-b_1-b_2,\qquad S'=b_2-b_1,\qquad T'=b_3-b_4.
\]
Here $v_1,v_2$ have negative first entry.
The two transverse coordinates are signed half-sums and half-differences
of $S',T'$. Put $m=s\mu=3/8$. Give labels $3,4$ priority over $1,2$.
There is a chain of edges with endpoint labels $1,2$ from a $123$
triangle to a $124$ triangle, consecutive edges sharing one endpoint.
Indeed, join these edge midpoints through triangles with only two
distinct labels. Paths end at the indicated three-label triangles,
allowing paths of length zero. The number of ends of type $123$ is
odd by degree, so one path has unlike ends (Figure~\ref{fig:chain}).
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.1cm,y=.72cm,every node/.style={font=\small}]
 \draw (-1,0)--(0,1)--(2,1)--(4,1)--(6,0)--(5,-1)--(3,-1)--(1,-1)--cycle;
 \draw (0,1)--(1,-1)--(2,1)--(3,-1)--(4,1)--(5,-1);
 \draw[line width=1.05pt,densely dashed] (.5,0)--(4.5,0);
 \foreach \x in {0,2,4} \fill (\x,1) circle(1.5pt) node[above] {$1$};
 \foreach \x in {1,3,5} \fill (\x,-1) circle(1.5pt) node[below] {$2$};
 \fill (-1,0) circle(1.5pt) node[left] {$3$};
 \fill (6,0) circle(1.5pt) node[right] {$4$};
\end{tikzpicture}
\caption{A chain of edges with labels $1,2$ on the triangulated
boundary of $Q$. At each step just one endpoint changes.}
\label{fig:chain}
\end{figure}

Use a row with $l\le t\le r\le .085$. Write
\[
 q=(r-d)/e\le .09,\qquad \eta=3(r-d)/(1-q)<.075.
\]
At either vertex of any chain edge $R=m-b_1-b_2\ge0$.
Both remaining slacks are positive by priority.
Since $b_1,b_2\le m$ and $2m<s$,
$|X_2|+|X_3|=\max(|S'|,|T'|)< b_3+b_4=s/2+X_1$.
A minimizing form on the face $f_1=1$ of the dual cube has transverse entries
bounded in magnitude by $q$, whence $X_1<r+q(s/2+X_1)$.
Therefore
\[
 X_1=d+R,\quad R<\eta,\quad
 |S'-m|\le R\ \text{at label one},\quad |S'+m|\le R\ \text{at label two}.
\]
At both endpoints of the initial and final edges respectively $T'\le-e+\eta$ and
$T'\ge e-\eta$ by the three-slack bound $s\rho=1/2$.
Changes of either endpoint from one chain edge to the next satisfy
\[
 |\Delta X_1|\le\eta,\qquad |\Delta X_2|,|\Delta X_3|\le2\eta .
\]
In fact along each edge from label one to two, $b_1$ increases
and $b_2$ decreases by at least $m-\eta$. The total of the
positive slack changes is at most $m$ by the side bound in
$m(S-S)$, and likewise for the negative changes. Thus the other
two change by at most $\eta$ each. The two transverse increments,
with fixed signs, are between $m-2\eta$ and $m$ since each is
a signed sum of the increments of $b_1$ and one other slack.
Subtract consecutive edge vectors.

Since $\ell\eta\sqrt{a^{-2}+8b^{-2}}<1$ on all three rows,
$p$ is constant separately on the two endpoint labels by integrality.
Write the two values as $P_1,P_2$. Up to sign put
\[
 p=A X_1+B S'+C T',\quad A\ge0,\qquad
 |Dp|^2=a^2 A^2+2b^2(B^2+C^2).
\]
Since $|B|+|C|\le |Dp|/b<4$, the width bound on $S$ gives
$A\ge8-|B|-|C|>4$.

\subsubsection*{Rounding in one plane.}
The form $p$ is primitive. In particular every integral form on the
difference lattice of a level plane extends to $L$, uniquely up to
an integral multiple of $p$.

Suppose first $P_1=P_2$. In that plane the four endpoint sites
of the first and last edges enclose the rectangle
\[
 |S'|\le\alpha=m-\eta,\qquad |T'|\le\theta=e-\eta .
\]
Indeed for each choice of signs one site dominates the corresponding
corner in both signed coordinates, which suffices by support functions.
The rectangle lies in $Q$ and all four slacks are positive there
since $b_1+b_2=m-R>\alpha$ and $b_3+b_4\ge1/2$ on the hull.

Use the inscribed ellipse, scaling $S',T'$ by $1/\alpha,1/\theta$.
For a nonzero integral plane form $u S'+v T'$, remove a real
multiple of $p$ from its extension to cancel the first coordinate.
This preserves the cross product with $p$. Hence
\[
 A_0\le |p|\sqrt{2(u^2+v^2)}
 \le \frac{\sqrt2\,\ell}{a\theta}\sqrt{\alpha^2u^2+\theta^2v^2}.
\]
The coordinate change to $(p,S',T')$ has determinant of modulus
$2A$. Since the $p$ levels are spaced by one in these coordinates,
the scaled plane covolume is
$2A\det L/(\alpha\theta)$. Thus for the plane's reciprocal dual
minima $y_1\ge y_2$,
\[
 y_1^2\le E=\frac{2\ell^2}{(a\theta A_0)^2},\qquad
 y_1y_2\le F=\frac{2\ell}{a\alpha\theta B_0}.
\]
Apply the product observation to $y_1^2,y_2^2$ and $E,F^2/E$.
Each row gives $E+F^2/E<4$. The planar case of
Lemma~\ref{lem:frame} gives a forbidden site.

Otherwise $|P_1-P_2|\ge1$. Interpolate each label's two extreme
sites to $T'=0$. At the midpoint of the two resulting points,
$|S'|\le\bar R$, the mean of their $R$ values. Thus
$d+\bar R\le r+q\bar R$ by the minimizing form, giving
$\bar R\le z_0=\eta/3$. By Cauchy's inequality applied to $Dp$,
\begin{align*}
 |P_1-P_2|^2
 &\le \ell^2\left((2z_0/a)^2+2((m+z_0)/b)^2\right)<4,\\
 ((P_1+P_2)/2)^2
 &\le \ell^2\left(((d+z_0)/a)^2+z_0^2/(2b^2)\right)<25/36 .
\end{align*}
The mean is at least $Ad>1/4$ since $A>|B|$. The difference
has modulus one, so the lower level has absolute value below $1/3$.

In coordinates transformed by $D^{-1}$ the dual of the plane lattice
is the orthogonal projection of $DL^*$ along $Dp$. Adjoining $Dp$
to lifts gives bounds $H\ell,J\ell$ on the first reciprocal minimum
and the product of both, respectively. The squared distance from
the origin to a site in the lower plane is therefore at most
\[
 \frac U9+\frac{(H\ell)^2+(J/H)^2}{4}<1
\]
by Pythagoras and Lemma~\ref{lem:frame}, using $|Dp|^{-2}\le U$.
This contradiction finishes the proof. All comparisons on the
ten rows are verified by \texttt{four.py} in rational arithmetic.
\end{proof}

\section{Checking the support estimates}\label{app:support}
We verify the lower bounds $\Psi(f)$ of Section~\ref{sec:support}.
In that section we made two estimates for $\min p\cdot z$ on a
triangle. Here we give all the inequalities used in computing them.
The estimates need hold only for the chosen triple of labels $T$,
which we also call the active indices. The free indices are $2,3,4$,
and the upper indices are $1,5$.

\subsection{The two upper slacks}
Work on a closed parameter box with corners denoted by subscripts
$-,+$. Use the lower corner in $a,b$ above.
At a vertex labelled $i\in\{1,5\}$ let $j$ be the other upper label.
Here $X\ge0$ by priority. Thus $z_i\ge1-\xi X$, $z_j\le1-\zeta X$
when we use the upper parameters in the row $\xi$ and the lower
in $\zeta$.
This preserves $\xi X>1$ and weakly increases the other slack.

For each free index $k$ with $(\lambda,\nu)=(\zeta_k,\xi_k)\ne(0,0)$
we eliminate the corresponding variable. Set $c=\nu \zeta -\lambda \xi$
and use the pair only when $c$ is nonnegative on inactive free indices.
Writing $c^+,c^-$ for its positive and negative parts, impose
\[
 \mu\Big(\nu u_j+\sum c_k^+ u_k\Big)
 \le \nu -\lambda +\mu\sum c_k^-=:D_0 .
\]
Indeed $\nu (1-\zeta X)+cX=\nu -\lambda \xi X\le \nu -\lambda$ and the active free entries
of $X$ are at most $\mu$. At label $1$ the other slack is
nonnegative, and $D_0\le0$ excludes the triple by strictness for $\lambda >0$.
At label $5$ use this cut only if $1$ is active and $D_0>0$,
capping the coefficient $\mu c_k^+$ of the single other active entry
at $D_0$. This also covers a negative first slack, since then $u_1=0$.

\subsection{Widths for the two-vertex estimate}
For \eqref{eq:paircost} we need a uniform upper bound $W$.
For $c=0$ bound the maximum of $z_j-z_i$ and its negative separately.
For the former use the lower parameters except that if $i$ is an upper
label, use the upper parameters in its row. Indeed loosening the other
rows cannot decrease this maximum. After tightening row $i$, restore
feasibility if necessary by decreasing the free entries, keeping $X_j$
fixed when $j$ is free. This works since $X_j\le1$ and the coefficients
are at most one. The new $z_i$ then vanishes and $z_j$ has not decreased.
At the chosen corner evaluate at zero, the unit points and
\[
 ((1-r)/(1-\ell r),(1-\ell)/(1-\ell r),0),\qquad
 ((1-v)/(1-\ell v),0,(1-\ell)/(1-\ell v)),
\]
the vertices obtained by intersecting the bounding planes.
The denominators are positive, since at least one of the two
parameters in each product is from a lower corner below one.
For the two upper labels also cancel the $z_h$ term in $z_j-z_i$,
choosing their order for $c\ge0$. Bound $c$ from above at the lower
corner. The remaining width is the range of the remaining coefficients
and zero, since
$z_5-z_1=(1-\ell)z_2-(1-r)z_3-(1-v)z_4$ and $z_3+z_4\le1$.

\subsection{The finite support calculation}

The file \texttt{cells} gives a dyadic subdivision, on the grid
$1/1024$, of the ordered parameter domain. Recursive subdivision checks
that each required cube is present or covered by its eight children,
ignoring cubes whose interiors miss the order condition. Closed cubes
cover the boundary by density. Each record specifies $x_0,B$.
The two types and their required bounds are specified
in Section~\ref{sec:support}.

All choices are rational. Each line starts with the three integers
$1024(\ell_-,r_-,v_-)$, the side length multiplied by $1024$,
then $32t,100d,100e$ for a tetrahedron or $-1,0,0$ otherwise.
The last entries give $10^8x_0$ and, for the Euclidean calculation,
$10^8B$ in row order, omitting entries below the diagonal.

For completeness, \texttt{cones.h} and \texttt{verify.cpp} implement the
following exact test. For each triple choose a maximal polygon vertex
at each label and one branch of each maximum in \eqref{eq:paircost}.
Impose $p\ge0$, $F\ge0$, and $F$ at most each chosen expression.
The union contains all required $(p,F)$. Polygon vertices are obtained
by intersecting boundary lines in pairs, keeping feasible intersections.
Without extra cuts the coordinate axes can be omitted since every axis
point admits a weak improvement in both coordinates, strict in one.
For $F=1$ enumerate every feasible intersection of three independent
bounding planes. Together with the coordinate rays at $F=0$ these
generate the cone by the vertex and recession decomposition. The
singleton tests are retained even for excluded triples. Coefficients in
the additional cuts are rounded outwards. More precisely, for
$N=1024$ multiply by $7N$, use $3\lfloor N c_k^+\rfloor$ on a
free entry and $\lceil 7N D_0\rceil$ on the right, and cap at this
rounded right side when required. For widths round each directional
maximum upwards to the grid before adding. When this gives $W\ge2$
for $c=0$ we omit the corresponding estimate.

On each cone, for $f=-\nabla(p\cdot z_+)B$, verify
\[
 p\cdot z_+(x_0)-\mu F\ge \Psi(f).
\]
Here $z_+$ uses the upper parameters.
For the Euclidean norm the generators suffice. For the other test use
\[
 dA+eA'=\max_{u,v'}\min(d u+e v',e u+d v'),
\]
over all signed entries of $f$ on distinct axes, since $e>d>0$.
For each pair the minimum is linear on either side of $u=v'$.
Besides testing the generators, test the positive combination of
each pair on opposite sides that lies on this plane. Indeed any
conical sum on one side can be decomposed into such combinations
and generators on that side by successively cancelling contributions
of opposite signs in $u-v'$. On the plane we need only
$(d+e)|u|$ as a bound for this pair.

Passing to the true parameters adds a nonnegative combination of
$z_2,z_3,z_4$ to $p\cdot z_+$. Its centre value dominates the change
of the right side by the singleton tests. For the second type use
the Lipschitz bound $(d+e)/10\le R/10$ in the maximum norm
and $RU\subset10\mathcal L$ at the upper corner.
This proves the support bounds for the expanded mesh, first for
generic directions and then by continuity.

\end{document}